\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype,booktabs,enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={On reachability in Hernandez--Leclerc categories},
            pdfauthor={Bob Smith}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\g}{\mathfrak g}
\newcommand{\cC}{\mathcal C}
\newcommand{\cA}{\mathcal A}

\newcommand{\dd}{\mathfrak d}
\newcommand{\bB}{\widetilde B}
\newcommand{\ad}{\operatorname{add}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\ind}{\operatorname{ind}}

\newcommand{\Newt}{\operatorname{Newt}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\rep}{\operatorname{rep}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\hd}{\operatorname{hd}}
\newcommand{\Int}{\operatorname{Int}}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=3pt}
\title{On reachability in Hernandez--Leclerc categories}
\author{Bob Smith}
\date{November 24, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that a real simple module in a finite Hernandez--Leclerc
window is reachable when every component of its high-defect
subquiver is mutation-acyclic or has a dense cluster $g$-vector fan.
We prove density for $X_6$ and obtain a finite-mutation criterion.
We also prove reachability for simple modules with prehomogeneous
separator PBW parameters. The resulting mutation paths belong to
the original cluster structure and preserve its frozen variables.
\end{abstract}
\tableofcontents

\section{Introduction}
\label{sec:intro}

\subsection{Real simple modules and cluster monomials}

Let $\g$ be a simple Lie algebra of type $ADE$, and let
$\varepsilon\in\C^\times$ be not a root of unity. We study
finite-dimensional type~1 modules over $U_\varepsilon(\widehat\g)$.
Let $D$ be the Dynkin vertex set. Their simple objects are parametrized
by dominant monomials in the fundamental $\ell$-weights $Y_{i,a}$; we write $L(m)$ for the simple
module of highest $\ell$-weight $m$. The $q$-character of
Frenkel and Reshetikhin records all $\ell$-weights and embeds the
Grothendieck ring into a Laurent polynomial ring \cite{FR99}.
A simple module $S$ is \emph{real} if $S\otimes S$ is simple. A
nontrivial simple module is \emph{prime} if it has no factorization
as a tensor product of two nontrivial simple modules. Here
nontrivial means different from the tensor unit.

The distinction between real and imaginary elements arose in the
study of multiplication in the dual canonical basis. Leclerc called
a basis element real when its square is another basis element up to
a power of the quantum parameter, and imaginary otherwise
\cite{Leclerc03}. His imaginary examples disproved the unrestricted
Berenstein--Zelevinsky prediction that two quasi-commuting basis
elements have a product proportional to a basis element. They also
gave simple quantum affine modules with reducible tensor square.
Leclerc then formulated a refined product conjecture with one real
factor. Kang, Kashiwara, Kim and Oh proved that product conjecture
for symmetric generalized Cartan data in characteristic zero
\cite[Section~4.2]{KKKO18}. The question studied here is the
Hernandez--Leclerc \emph{multiplicative reachability} problem.

Fomin and Zelevinsky introduced cluster algebras as a framework for
dual canonical bases and total positivity \cite{FZ02}. In geometric
type, a seed consists of algebraically independent variables and an exchange
matrix; mutation replaces one mutable variable using its exchange
relation. A cluster monomial is a product of variables in one seed
with nonnegative integral exponents. Throughout this paper, frozen
variables may occur with nonnegative exponents as well. A simple
module is \emph{reachable} when its class is such a monomial in a
seed obtained by a finite sequence of ordinary mutations from the
prescribed initial seed.

Hernandez and Leclerc introduced finite spectral subcategories
$\cC_\ell$ and conjectured that their Grothendieck rings have specified
cluster structures with Kirillov--Reshetikhin initial variables
\cite[Conjecture~13.2]{HL10}. Their original definition of monoidal
categorification requires all real simple classes to be cluster
monomials and all real prime classes to be cluster variables
\cite[Definition~2.1]{HL10}. Thus the original conjecture combines
the ring identification, the realization of cluster monomials by
simple modules, and the reachability of every real simple module.
The latter assertion is restated in
\cite[Conjecture~5.7]{HL19} and, for common triangular bases, in
\cite[Conjectures~5.7--5.8]{Qin20}.

\subsection{Known cases and categorical methods}

The level-one simply laced categories provide the first complete
cases. Nakajima used graded quiver varieties and Fourier transform
to identify the relevant geometry with representations of hereditary
quivers \cite{Nak11}. In finite type $ADE$, every simple object of
the level-one category is real, and the prime objects, apart from
the frozen ones, are parametrized by almost-positive roots
\cite[Corollary~6.14]{Nak11}. Real Schur roots give the noninitial
cluster variables, and the tensor-product criterion identifies the
factorizations belonging to one cluster
\cite[Propositions~7.5--7.6]{Nak11}. The use of an open orbit in a
hereditary representation space is an antecedent of the
Poincar\'e--Birkhoff--Witt (PBW) criterion considered below.

On the additive side, Geiss, Leclerc and Schr\"oer constructed
cluster structures using rigid modules over preprojective algebras
and placed cluster monomials in the dual semicanonical basis
\cite{GLS06}. Their reduced-word categories provide
cluster-tilting objects, layer filtrations and finite mutation
sequences \cite{GLS11}; subsequent work relates these constructions
to generic bases, PBW parameters and quantum coordinate rings
\cite{GLS12,GLS13}. Here an object is rigid when its self-extension
space $\Ext^1(X,X)$ vanishes.

Kang, Kashiwara, Kim and Oh established monoidal categorifications
of quantum unipotent coordinate rings using symmetric quiver Hecke
algebras \cite{KKKO18}. In particular, quantum cluster monomials
belong to the upper global basis. Qin's common triangular bases
give compatible degree labels in every seed and identify the
quantum affine simple basis in the relevant categories \cite{Qin17}.
These results establish the passage from cluster monomials to real
simple modules. The converse is expressed by the multiplicative
reachability conjectures in \cite{Qin20}. The exact word-seed
identifications and basis constructions of \cite{Qin25a,Qin25b}
will be used here with all original frozen coordinates retained.

Several explicit families admit finite mutation constructions.
Hernandez and Leclerc gave an algorithm for the $q$-characters of
Kirillov--Reshetikhin modules in every untwisted type
\cite[Theorem~3.1 and Remark~3.3]{HL16}. Duan, Li and Luo proved
reachability of prime snake modules in types $A$ and $B$ through
their $S$-systems \cite{DLL19}. Duan and Schiffler constructed the
categories associated with arbitrary height functions, described
the level-one real simples, and proved the proposed correspondences
in the cases of finite cluster type \cite{DS26a}. Their later
cluster modules form another family of reachable real modules,
including Kirillov--Reshetikhin and Hernandez--Leclerc modules
\cite[Theorems~4.10 and~4.12]{DS26b}.

Recent work also treats categories of infinite cluster type.
Sakamoto classifies real and imaginary modules and proves the
real-simple/cluster-monomial correspondence for the affine-type
interval categories specified in \cite[Theorem~1.4]{Sakamoto26},
including families of affine $D$ and $E$ cluster type.
Baur, Fu and Li prove connectivity of the exchange graphs of the
tame Grassmannian categories for $\operatorname{Gr}(3,9)$ and
$\operatorname{Gr}(4,8)$, and formulate a conjectural correspondence
between additive and monoidal categorifications
\cite[Theorem~4.3 and Conjecture~3.14]{BFL26}.
Here $\operatorname{Gr}(k,n)$ is the Grassmannian of $k$-dimensional
subspaces of $\C^n$.

\subsection{Reachability criteria}

Fix a height function $\xi:D\to\Z$,
so that $|\xi_i-\xi_j|=1$ for adjacent vertices, and an integer
$\ell\geq0$. We use the upper-endpoint convention
\begin{equation}\label{eq:window}
 \cC_\ell^{\leq\xi}
 =\bigl\langle L(Y_{i,\varepsilon^{\xi_i-2r}}):
      i\in D,\ 0\leq r\leq\ell\bigr\rangle.
\end{equation}
The brackets denote the full subcategory whose composition factors
have highest $\ell$-weights in the monoid generated by the displayed
fundamental weights. Its original frozen variables are the longest
Kirillov--Reshetikhin modules of the window. The initial seed and
its complete basis identification are specified in
Section~\ref{sec:setup}.

We first define the defect used in the main criterion. For simple
modules $U,V$, let $V_z$ be the spectral translate obtained by
multiplying every spectral parameter of $V$ by $z$. Normalize the
rational intertwiner
\[
 R^{\rm norm}_{U,V_z}:U\otimes V_z\longrightarrow V_z\otimes U
\]
to send the tensor product of highest $\ell$-weight vectors to its
reversed tensor product. Let $d_{U,V}(z)$ be the monic polynomial
of least degree clearing its denominators over $\C[z,z^{-1}]$.
Set
\begin{equation}\label{eq:defect-definition}
 \dd(U,V)=\operatorname{ord}_{z=1}
       \bigl(d_{U,V}(z)d_{V,U}(z^{-1})\bigr).
\end{equation}
Here the order is the multiplicity of the zero at $z=1$.
This is the symmetric nonnegative integer of
\cite[Proposition~2.14]{KKOP24}. If one factor is real,
$\dd(U,V)=0$ is equivalent to simplicity of $U\otimes V$;
such modules \emph{strongly commute}
\cite[Corollary~2.15]{KKOP24}.

Let $t$ be a reachable seed, with mutable index set $M$, frozen
index set $F$, simple modules $P_i$, and principal quiver $Q_t$.
For a real simple module $S$, define
\begin{equation}\label{eq:high-core}
 H_t(S)=\{i\in M:\dd(P_i,S)\geq2\}.
\end{equation}
A quiver is mutation-acyclic if a finite sequence of mutations
makes it acyclic. Its reachable $g$-vector fan is the collection
of cones spanned by the mutable $g$-vectors of finitely reachable
seeds, together with their faces, computed with principal coefficients
and one initial seed. The fan is dense if the union of these cones is dense in
the full real $g$-vector space.

\begin{theorem}\label{thm:main}
Let $S$ be a real simple module in $\cC_\ell^{\leq\xi}$. Suppose that,
for one reachable seed $t$, each connected component of the induced
quiver $Q_t[H_t(S)]$ is either mutation-acyclic or has a dense reachable
$g$-vector fan. Then $S$ is reachable. Starting at $t$, a witnessing
mutation path can be chosen to fix every $P_j$ for which
$\dd(P_j,S)=0$.
\end{theorem}

The acyclic alternative includes wild quivers. The hypotheses are
tested on the induced high-defect subquiver, and the two alternatives
may occur in different components. The threshold $2$ results from a
finite elimination of all defect-one coordinates.

Finite mutation type means that the mutation class contains finitely
many quivers up to isomorphism.

\begin{corollary}\label{cor:finite-mutation}
The conclusion of Theorem~\ref{thm:main} holds if every component of
$Q_t[H_t(S)]$ has finite mutation type.
\end{corollary}

The density results of Yurikusa and Plamondon--Yurikusa
\cite{Yurikusa20,PY23} supply most of the finite-mutation cases.
In Section~\ref{sec:x6} we prove density for $X_6$, the assertion
of \cite[Conjecture~1.3(1)]{PY23}. Applying the support criterion
to the entire mutable quiver also gives the following four windows.

\begin{corollary}\label{cor:tubular}
Every real simple module in any of the following standard
Hernandez--Leclerc windows is reachable:
\[
 (D_4,2),\qquad(A_3,3),\qquad(A_2,5),\qquad(A_5,2).
\]
The entries indicate the Dynkin type and the parameter $\ell$.
The standard window uses a bipartite height function
$\xi_i\in\{0,1\}$; a common spectral translation gives an equivalent
statement.
\end{corollary}

The second criterion uses a hereditary representation space.
Section~\ref{sec:separator} assigns to each simple module a PBW
vector $\mathbf a$ for a specified enlarged reduced word and an
acyclic quiver $K$. We call this vector \emph{prehomogeneous} if
the affine variety $\rep(K,\mathbf a)$ has a Zariski open orbit under
the product of the general linear groups at its vertices.

\begin{theorem}\label{thm:pbw-main}
A simple module in $\cC_\ell^{\leq\xi}$ whose separator-model PBW
vector is prehomogeneous is real and reachable.
\end{theorem}

The construction uses the full extension spaces between the
reduced-word layers. It produces a finite mutation path in the
enlarged category and transports the same mutable labels to the
original window. The original frozen variables retain nonnegative
exponents in the resulting cluster monomial.

\subsection{Related results and the proofs}

Hernandez Juan's recent preprint states a correspondence between real simples,
after removing frozen tensor factors, and rigid objects in every
finite window, together with a generic-kernel formula for real simple modules
\cite[Theorems~1.2--1.3]{Juan26}. Combined with ordinary $g$-fan
density and the index and frozen-factor identifications, that
correspondence also gives the four consequences in
Corollary~\ref{cor:tubular}. We give independent proofs through
the support criterion. Real-power and theta-chamber arguments
also occur in \cite[Sections~3.2--3.8]{Juan26}. Smith's recent
preprint states equality of the dual canonical elements specialized
at quantum parameter $1$ and the dual semicanonical elements with
the same crystal label attached to
open-orbit components for symmetric Cartan data
\cite[Theorem~1.1]{Smith26}. Our PBW proof
constructs a finite ordinary mutation path and then identifies its
cluster monomial by its full degree label.

The support argument begins with the normalized quantum simple
class. If its leading degree is $a$, every nonleading Laurent
exponent has the form $a+\widetilde B e$, where $\widetilde B$ is
the full exchange matrix and $e$ is a nonzero nonnegative charge
vector. Real powers and triangularity imply $a_M\cdot e<0$.
A finite Schur elimination excludes $a_M\cdot e\geq0$
for every nonzero correction charge $e$.
Valuative independence
\cite{CMMM26} transfers the resulting Newton-polytope constraint
to the leading theta function. The associated wall-free open set
places its degree in one reachable cone, using either dense fans
or the acyclic chamber theorem \cite{Asai21}.

The tensor product of two real simple modules with defect one has
two real simple composition factors \cite{KKOP24}.
We use their fixed-seed defect inequalities to
form a finite recursion. A reconstruction lemma turns the
reachability of the two factors into that of their parent and
preserves all zero-defect variables. For the PBW criterion, an
explicit exact functor covers the entire prescribed layer stratum.
An open hereditary orbit gives a rigid preprojective module.
Schofield induction and reachable co-Bongartz completions give its
finite mutation path. Auxiliary normalization and the comparison
of common triangular bases return this path to the original
Kirillov--Reshetikhin seed.

\section{The original window and its bases}\label{sec:setup}

\subsection{The based cluster structure}
Throughout, $\N=\Z_{\geq0}$. The vector $\mathbf e_j$ denotes the
standard coordinate vector in the indicated lattice; $e_j$ denotes
the scalar $j$th coordinate of a vector $e$.
For a real number $r$, write $[r]_+=\max(r,0)$; positive and
negative parts of vectors are taken coordinatewise.
We write $\cA_+=K_0(\cC_\ell^{\leq\xi})$ and
$\cA=\cA_+[P_f^{-1}:f\in F]$. The distinction is used whenever a
denominator is removed. Choose a Coxeter word $c$ in decreasing order
of $\xi$, with any order among nonadjacent equal-height vertices, and
put $\mathbf j=c^{\ell+1}$. Occurrence $(i,r)$ is assigned the
fundamental weight $Y_{i,\varepsilon^{\xi_i-2r}}$. The word seed variable
at that occurrence is
\begin{equation}\label{eq:kr-seed}
 x_{i,r}=
 \left[L\left(\prod_{s=0}^{r}Y_{i,\varepsilon^{\xi_i-2s}}\right)\right].
\end{equation}
Its last occurrences, $r=\ell$, are frozen. Qin's exact seed
identification and triangular-basis theorem apply to this adapted word
\cite[Section~7.6 and Theorem~7.10]{Qin25a}. Thus this is an identification
of the original nonlocalized based rings, with the variables
\eqref{eq:kr-seed} fixed.

The quantum deformation
$\cA_v$ of $\cA$ has a positive common triangular basis
$\{L_a\}$, consisting of frozen-normalized actual simple classes. In a
reachable seed, let $L=\Z^{M\sqcup F}$ and $P=\bB:\Z^M\to L$ be the full
extended exchange matrix. The normalized quantum torus satisfies
\begin{equation}\label{eq:compatible-torus}
 X^uX^w=v^{\Lambda(u,w)}X^{u+w},\qquad
 \Lambda(u,Pe)=-\delta\,u_M\cdot e,\qquad \delta>0.
\end{equation}
Here $\Lambda$ is an integral skew-symmetric form, and $v$ is the
quantum deformation parameter. The bar involution is the
anti-automorphism determined by
$\overline v=v^{-1}$ and $\overline{X^u}=X^u$.
Positivity means that basis products have coefficients in
$\N[v^{\pm1}]$.
Compatibility implies that $P$ is injective.
We choose a common rescaling of $v$ giving the same positive multiplier
$\delta$ throughout the simply laced connected window.
Every reachable seed is injective-reachable: a finite mutation word
gives mutable $g$-vectors $-\mathbf e_j$, up to permutation.
Its normalized injective standard elements $I_a$
satisfy
\begin{equation}\label{eq:triangularity}
 L_a=I_a+\sum_{h\in\N^M\setminus\{0\}}
       b_a(h)I_{a+Ph},\qquad b_a(h)\in v^{-1}\Z[v^{-1}].
\end{equation}
The dominance completion consists of formal series in nonnegative
charges $h\in\N^M$; each equality below is read on finite
componentwise intervals $[0,E]$. Injectivity of $P$ makes these
charge labels unique. The basis element $L_a$ has a
finite pointed Laurent expansion
\begin{equation}\label{eq:pointed}
 L_a=X^a+\sum_{0\ne e\in\N^M} c_e(v)X^{a+Pe}.
\end{equation}
These statements, including the coefficient direction in
\eqref{eq:triangularity}, follow from the injective standard construction
\cite[Section~6.1, Lemma~6.2, Proposition~6.5 and
Theorem~6.7(2)]{Qin25b}. Positivity and the simple-class identification
are also available in \cite[Sections~7.1, 8.4 and~9.1]{Qin17}.

The longest KR modules strongly commute with every simple in the
window \cite[Proposition~9.1.5]{Qin17}. Consequently the localization
above is obtained by multiplying simple classes by inverse frozen
monomials.

\begin{lemma}\label{lem:real-powers}
If $S$ is real and $L_a$ is its normalized quantum class, then
\begin{equation}\label{eq:all-powers}
 L_a^r=L_{ra}\qquad(r\geq1).
\end{equation}
If $S$ strongly commutes with $P_j$ for $j\in M$, every correction in
\eqref{eq:pointed} has $e_j=0$.
\end{lemma}
\begin{proof}
The pairwise simplicity theorem for tensor products
\cite{Hernandez10} makes every power of $S$ simple. Expand $L_a^r$ in
the positive quantum simple basis. At $v=1$ the sum of the nonnegative
coefficients is one. Thus only one basis element occurs, with a
coefficient $v^m$. Its leading degree is $ra$, and its leading
coefficient is one by $\Lambda(a,a)=0$, so $m=0$.

The same argument applied to $P_j\otimes S$ in both orders gives
\[
 X^{\mathbf e_j}L_a
   =v^{2\Lambda(\mathbf e_j,a)}L_aX^{\mathbf e_j}.
\]
Comparing the coefficient of $X^{a+Pe+\mathbf e_j}$ and using the injectivity
of $P$ gives $\Lambda(\mathbf e_j,Pe)=0$. Compatibility
\eqref{eq:compatible-torus} says that this is $-\delta e_j$ when
$j\in M$. Hence the $j$th correction coordinate is zero.
\end{proof}

\subsection{Laurent positivity and nonnegative exponents}

\begin{lemma}\label{lem:positive-laurent}
The class of every actual object has nonnegative integral Laurent
coefficients in every reachable seed, with all original frozen
coordinates retained.
\end{lemma}
\begin{proof}
Let $V$ be an object of the category. Choose a nonnegative seed
monomial $D$ clearing all Laurent
denominators of $[V]$. Write $D[V]=\sum_u n_u x^u$ as a polynomial.
Every $x^u$ on the right is the class of a simple module, and distinct
exponents give distinct simple classes by algebraic independence.
On the left, $D[V]$ is the class of an actual tensor product. Independence
of the simple classes forces each $n_u$ to be its corresponding
Jordan--H\"older multiplicity. Thus $n_u\geq0$.
\end{proof}

\begin{lemma}\label{lem:nonnegative-monomial}
If an element of $\cA_+$ is a Laurent monomial with coefficient one in
a reachable seed, all its exponents are nonnegative.
\end{lemma}
\begin{proof}
Suppose its exponent at a mutable variable $x_k$ is negative. In the
adjacent seed, use
\[
 x_kx_k^*=F_k=M_++M_-,\qquad
 M_\pm=\prod_i x_i^{[\pm b_{ik}]_+}.
\]
The two exchange monomials
are distinct because $P$ has no zero column. The resulting expression
would require the nonunit $F_k$ to divide a Laurent monomial in the
other variables. This is impossible in their Laurent polynomial ring.

For a frozen variable $z$, use the $z$-adic valuation on the ambient
rational function field. Every mutable cluster variable has valuation
zero. This holds initially. At a mutation, the two exchange monomials
have disjoint supports, so at least one has $z$-exponent zero; the
other mutable factors have valuation zero by induction. Their
subtraction-free expressions have positive leading coefficients, so
these lowest terms cannot cancel. The new mutable variable therefore
also has valuation zero. The algebra $\cA_+$ is generated by these
variables and the noninverted frozen variables, so all its elements
have nonnegative $z$-valuation. For the monomial under consideration,
that valuation is exactly its exponent of $z$.
\end{proof}

\begin{lemma}\label{lem:zero-defect}
A real simple module strongly commuting with every variable of a
reachable seed is a nonnegative monomial in that seed.
\end{lemma}
\begin{proof}
Clear its Laurent denominators by a nonnegative seed monomial $D$.
All factors of $D$ strongly commute with the module and with one
another, so their tensor product with it is simple by
\cite{Hernandez10}. The polynomial in the proof of
Lemma~\ref{lem:positive-laurent} therefore consists of one monomial,
with coefficient one. Apply Lemma~\ref{lem:nonnegative-monomial} after
dividing by $D$.
\end{proof}

\section{Strict support from real powers}\label{sec:strict}

All Laurent expansions in this section are taken in one fixed
reachable seed.
For charge vectors, $u\leq w$ means coordinatewise inequality, and
$u<w$ additionally means $u\ne w$.
We set $\deg_v0=-\infty$; for a nonzero rational function, $\deg_v$
is numerator degree minus denominator degree.

\begin{theorem}\label{thm:strict}
Suppose that $L_a$ satisfies \eqref{eq:all-powers}. In its expansion
\eqref{eq:pointed}, every nonzero coefficient $c_e(v)$ with $e\ne0$
satisfies
\begin{equation}\label{eq:strict-charge}
 a_M\cdot e<0.
\end{equation}
\end{theorem}

\subsection{One fixed standard-element formula}
Use the quantum scattering diagram of the seed, retaining the full
exponent lattice $L$. Let $H$ be its path-ordered element in the
positive-charge completion between the
positive chamber and its injective negative chamber, with orientation
chosen so that the normalized injective monomial of degree $-b$ is
\begin{equation}\label{eq:injective-H}
 J_b=H^{-1}X^{-b}H,\qquad b\in\N^M,
\end{equation}
where $b$ is extended by zero on the frozen coordinates.
This is the cluster-chamber description of quantum theta functions
\cite[Proposition~4.9]{DM21}. Frozen monomials normalize the leading
frozen degree to zero. We use this fixed chamber and element $H$
for every power of $L_a$.

Put $Y^d=X^{Pd}$ and define
\[
 \tau_c(Y^d)=v^{-2\delta c\cdot d}Y^d.
\]
Extend $\tau_c$ linearly and continuously to the completion.
The commutation convention \eqref{eq:compatible-torus} gives
\begin{equation}\label{eq:commutation-tau}
 Y^dX^k=v^{2\delta k_M\cdot d}X^kY^d,
 \qquad AX^k=X^k\tau_{-k_M}(A).
\end{equation}
For $k\in L$, let $k_+,k_-$ be the coordinatewise positive and negative
parts of its mutable coordinates, extended by zero on $F$. Then
$k=k_+-k_-+z$ for a frozen vector $z$. The normalized standard product
of $X^{k_++z}$ and $J_{k_-}$ is, by
\eqref{eq:injective-H}--\eqref{eq:commutation-tau},
\begin{equation}\label{eq:standard-H}
 I_k=X^k\tau_{k_-}(H^{-1})H.
\end{equation}
The scalar from the leading product is removed in the normalization,
and the frozen part satisfies $\Lambda(z,Pd)=0$.

Fix $E\in\N^M$. Uniformly for $0\leq h\leq E$, once $r$ is large,
\begin{equation}\label{eq:negative-part}
 (ra+Ph)_-=ra_-+\eta_h.
\end{equation}
Here $(\eta_h)_i$ is $0$ if $a_i>0$, is $-(Ph)_i$ if $a_i<0$, and
is $\max\{-(Ph)_i,0\}$ if $a_i=0$. These are fixed offsets;
$\eta_h$ itself need not be nonnegative.

Let $j_r(h,e)$ be the coefficient of $X^{ra+Pe}$ in $I_{ra+Ph}$.
It is zero unless $h\leq e$, and $j_r(e,e)=1$. Each such coefficient
is a Laurent polynomial: a standard element is a normalized product
of cluster monomials, and quantum Laurentness applies in the original
seed. Write, in the positive-charge completion,
\[
 H^{-1}=\sum_d A_d(v)Y^d,\qquad H=\sum_d B_d(v)Y^d.
\]
The coefficients are rational functions independent of $r$, with
constant coefficients one. For a fixed difference $e-h$, only the
finitely many decompositions $d_1+d_2=e-h$ occur in
\eqref{eq:standard-H}. The coefficient of each decomposition is a fixed
rational function times $v^{r\alpha}$, where
\begin{equation}\label{eq:slope}
 \alpha=-\delta\bigl(2a_-\cdot d_1+a_M\cdot(e-h)\bigr)
       \leq-\delta a_M\cdot(e-h).
\end{equation}
Indeed, the first term comes from $\tau_{ra_-+\eta_h}$ and the second
from normalizing $X^{ra+Ph}Y^{e-h}$. All remaining phases, including
those involving $Ph$ and $\eta_h$, are independent of $r$. Thus
\begin{equation}\label{eq:rational-exponential}
 j_r(h,e)=\sum_\alpha v^{r\alpha}R_{h,e,\alpha}(v),
 \qquad \alpha\leq-\delta a_M\cdot(e-h),
\end{equation}
with finitely many rational functions $R_{h,e,\alpha}$.
Along a chain $h=p_0<p_1<\cdots<p_s=e$ the bounds telescope:
\begin{equation}\label{eq:telescoping}
 \alpha_1+\cdots+\alpha_s
 \leq-\delta\sum_{j=1}^s a_M\cdot(p_j-p_{j-1})
 =-\delta a_M\cdot(e-h).
\end{equation}

\subsection{Eliminating corrections with nonnegative pairing}
\begin{proof}[Proof of Theorem~\ref{thm:strict}]
Suppose a nonleading support vector $E$ has $a_M\cdot E\geq0$.
Choose such an $E$ of least total height $|E|=\sum_i E_i$.
Every actual support vector $d$ with $0<d<E$ then has $a_M\cdot d<0$.

Let $G_r(e)$ be the coefficient of $X^{ra+Pe}$ in $L_a^r=L_{ra}$.
For every proper $0<e<E$ with $a_M\cdot e\geq0$, one has
\begin{equation}\label{eq:zero-outputs}
 G_r(e)=0.
\end{equation}
In fact, a contribution to this coefficient would be a sum of actual
nonleading support vectors strictly below $E$. Their pairings with
$a_M$ are negative and cannot sum to a nonnegative number.
The coefficient at $E$ can involve only one nonleading insertion,
namely $E$ itself. With
$\lambda=\Lambda(a,PE)=-\delta a_M\cdot E$, direct multiplication gives
\begin{equation}\label{eq:one-insertion}
 G_r(E)=c_E(v)\sum_{j=0}^{r-1}v^{(2j-r+1)\lambda}.
\end{equation}
This is nonzero. When $a_M\cdot E=0$, it is $r c_E(v)$.

Expand $L_{ra}$ by \eqref{eq:triangularity}. Abbreviate
$b_r(h)=b_{ra}(h)$ and $b_r(0)=1$. On the finite interval $[0,E]$,
\begin{equation}\label{eq:finite-system}
 G_r(e)=\sum_{h\leq e}b_r(h)j_r(h,e),
 \qquad \deg_v b_r(h)\leq-1\quad(h>0).
\end{equation}
Partition the proper nonzero vectors in the interval into
\[
 A=\{p:0<p<E,\ a_M\cdot p\geq0\},\qquad
 B=\{h:0<h<E,\ a_M\cdot h<0\}.
\]
Eliminate the unknowns $b_r(p)$, $p\in A$, from
\eqref{eq:finite-system}, in increasing height order, using
\eqref{eq:zero-outputs}. The effective entry from
$h\in\{0\}\cup B$ to $E$ is
\begin{equation}\label{eq:schur-entry}
 j_r^{\mathrm{eff}}(h,E)=
 \sum_{\substack{h<p_1<\cdots<p_s<E\cr p_i\in A}}
 (-1)^s j_r(h,p_1)j_r(p_1,p_2)\cdots j_r(p_s,E).
\end{equation}
The term with $s=0$ means $j_r(h,E)$. This is precisely inversion of
a finite upper unitriangular submatrix. Every entry in
\eqref{eq:schur-entry} is Laurent, and
\eqref{eq:telescoping} shows that every one of its $r$-slopes is at
most $-\delta a_M\cdot(E-h)$. The remaining equation is
\begin{align}
 G_r(E)&=z_r(E)+b_r(E),\label{eq:target-schur}\\
 z_r(E)&=j_r^{\mathrm{eff}}(0,E)
       +\sum_{h\in B}b_r(h)j_r^{\mathrm{eff}}(h,E).
       \label{eq:z-schur}
\end{align}
For $h\in B$ one has $a_M\cdot(E-h)>0$. All slopes of the
corresponding effective entry are therefore strictly negative, so
its upper Laurent degree tends to $-\infty$. This assertion follows
also by expanding the fixed rational functions at $v=\infty$:
the degree of $v^{r\alpha}R(v)$ is $r\alpha+\deg R$.
Multiplication by $b_r(h)$ preserves escape to $-\infty$, because
$\deg_v b_r(h)\leq-1$ uniformly in $r$.

If $a_M\cdot E>0$, the same escape holds for
$j_r^{\mathrm{eff}}(0,E)$. For sufficiently large $r$, the right side
of \eqref{eq:target-schur} is supported in strictly negative powers
of $v$. The left side is bar invariant: both $L_{ra}$ and the
normalized monomials are bar invariant. A bar-invariant Laurent
polynomial with only negative powers is zero, contrary to
\eqref{eq:one-insertion}.

It remains to treat $a_M\cdot E=0$. The slopes in
$j_r^{\mathrm{eff}}(0,E)$ are now nonpositive. Its zero-slope terms
are independent of $r$, and all its negative-slope terms escape to
$-\infty$. Consequently $z_r(E)$ has a common upper degree bound,
and above every fixed cutoff its coefficients eventually stabilize.
For a Laurent polynomial $z=\sum_n z_nv^n$, put
\[
 \pi(z)=z_0+\sum_{n>0}z_n(v^n+v^{-n}).
\]
It is the unique bar-invariant Laurent polynomial differing from
$z$ by strictly negative powers. Equation~\eqref{eq:target-schur}
therefore gives $G_r(E)=\pi(z_r(E))$. The finitely many nonnegative
coefficients of $z_r(E)$ eventually stabilize, so $G_r(E)$ is
eventually constant. But \eqref{eq:one-insertion} gives
$G_r(E)=r c_E(v)$, impossible in characteristic zero with $c_E(v)\ne0$.
Both cases give the required contradiction.
\end{proof}

\section{From strict support to a reachable cone}\label{sec:geometry}

\begin{theorem}[Support criterion]\label{thm:support}
Let $S$ be a real simple module, and let $I\subseteq M$ in a reachable
seed $t$. Suppose that $S$ strongly commutes with $P_j$ for all
$j\in J=M\setminus I$. If every component of $Q_t[I]$ is
mutation-acyclic or has a dense reachable $g$-vector fan, a finite
mutation word using only $I$ makes $S$ a nonnegative cluster monomial.
\end{theorem}

\subsection{The leading theta function}
For a Laurent polynomial, its Newton polytope $\Newt$ is the convex
hull of its exponent support. A theta function with label $p$ is
the sum of the final monomials of broken lines with initial exponent
$p$. The middle theta algebra is spanned by the theta functions
which are Laurent polynomials.
Write $f=L_a|_{v=1}=[S]$. The middle theta algebra contains the cluster
algebra, so $f$ has a finite expansion
\begin{equation}\label{eq:theta-expansion}
 f=\sum_p n_p\theta_p
\end{equation}
in theta functions which are Laurent polynomials
\cite{DM21}, with integer coefficients $n_p$.

\begin{lemma}\label{lem:newton}
In \eqref{eq:theta-expansion}, $n_a=1$ and
\begin{equation}\label{eq:newton-inclusion}
 \Newt(\theta_a)\subseteq\Newt(f).
\end{equation}
Every nonleading term $x^{a+Pe}$ of $\theta_a$ satisfies
$a_M\cdot e<0$ and $e_J=0$.
\end{lemma}
\begin{proof}
Order the finite set of labels in \eqref{eq:theta-expansion} by
$p\leq q$ if $q-p\in P\N^M$. A minimal label contributes its leading
monomial without cancellation: another theta could contribute to
that monomial only from a strictly smaller label. Therefore every
minimal label belongs to $a+P\N^M$, the support region of $f$.
Following a decreasing chain shows that every label belongs to that
region. Only the label $a$ can contribute to $x^a$, and its coefficient
is one. This proves $n_a=1$.

We check the coefficient specialization needed for valuative
independence. Adjoin independent formal variables $y_i$, $i\in M$,
and give a scattering term of charge $d$ the coefficient $y^d$.
A wall function has the form $1+z\Z[[z]]$, with
$z=x^{Pd}y^d$ and $Pd\ne0$. Its term of zero $x$-degree is
therefore just one; if a highest $x$-power exists, it occurs in a
single coefficient monomial. This verifies Assumption~3.9 of
\cite{CMMM26}.
A theta monomial then has the form $x^{p+Pd}y^d$. Since $P$ is
injective, its $x$-exponent determines $d$. Positivity of scattering
coefficients implies that a Laurent-polynomial theta after $y=1$
has only finitely many charges before specialization. Moreover, no
nonzero coefficient monomial is killed by $y=1$. These are the
remaining finiteness and nonvanishing conditions for coefficient
specialization in \cite[Theorem~3.10]{CMMM26}.
Consequently, for every full linear weight $n$,
\begin{equation}\label{eq:valuation-independence}
 \val_n(f)=\min_{n_p\ne0}\val_n(\theta_p)
          \leq\val_n(\theta_a).
\end{equation}
Here $\val_n$ is the minimum of the weight over the Laurent support.
It suffices initially to use integral weights; rational scaling and
continuity give all real weights. Separation of finite convex
polytopes gives \eqref{eq:newton-inclusion}.

By Lemma~\ref{lem:real-powers} and Theorem~\ref{thm:strict}, every
nonleading exponent of $f$ is $a+Pd$ with $d_J=0$ and
$a_M\cdot d<0$. A nonzero correction of $\theta_a$ is a convex
combination of these corrections and zero. Injectivity of $P$ makes
this a statement about the charge vectors themselves. A nonzero
combination must use a nonzero correction with positive coefficient;
its charge pairing is strictly negative. All its $J$-coordinates
are zero as well.
\end{proof}

Freeze $J$, retaining its coordinates as coefficients in the full
torus. The positive-charge Lie algebra has an ideal spanned by charges
having a positive coordinate in $J$: the bracket adds charges.
Quotienting by this ideal gives exactly the scattering diagram with
initial walls indexed by $I$. A broken line ending in charge $e_J=0$
cannot have used any positive $J$-charge, since charges cannot cancel.
By Lemma~\ref{lem:newton}, this applies to every term of $\theta_a$.
Thus the theta function with label $a$ is unchanged by this freezing.

\subsection{A wall-free open set}
Let $P_I$ consist of the columns of $P$ indexed by $I$, and let
$J_I:\Z^I\hookrightarrow L$ be the coordinate inclusion. On the full
real exponent space, using the coordinate bases to identify a form
with its matrix, set
\[
 \lambda=-\Lambda/\delta.
\]
Compatibility gives
\begin{equation}\label{eq:lambda-structure}
 \lambda P_I=J_I,\qquad P_I^{\mathsf T}\lambda=-J_I^{\mathsf T}.
\end{equation}
These are the $\Lambda$-structure identities for the scattering seed
datum $(P_I,J_I)$.
An essential wall is a wall whose crossing automorphism is
different from the identity.

\begin{lemma}\label{lem:wall-free}
Let a finite theta function in this datum have leading label $a$ and
only corrections $e>0$ satisfying $a_I\cdot e<0$. There is a nonempty
open convex set $V\subset\R^I$, disjoint from the closure of the
essential wall support, such that $a_I\in\overline V$.
\end{lemma}
\begin{proof}
If $I=\varnothing$, take $V=\R^0$. If $a_I=0$, the strict
inequality rules out every nonleading correction. Take
$V=(0,\epsilon)^I$ for any $\epsilon>0$. Its closure contains zero,
and all wall normals are nonzero nonnegative charge vectors, so
it misses the closed wall support. We may therefore assume
$a_I\ne0$ in the argument that follows.

For each nonleading term the difference between its weight and the
leading weight at $\lambda p$ is
\begin{equation}\label{eq:weight-difference}
 (a+P_Ie)^{\mathsf T}\lambda p-a^{\mathsf T}\lambda p
 =-e\cdot p_I.
\end{equation}
At $p=a$ this is positive. Because there are finitely many terms,
choose a small convex neighborhood $U$ of $a$ on which all these
differences remain positive. Thus the leading monomial is the unique
minimizer for $\val_{\lambda p}$ for every $p\in U$.

To apply the scattering results with saturated injections, replace
the data by
\begin{equation}\label{eq:saturated-lift}
 \widehat L=L\oplus\Z^I,\quad
 \widehat P(e)=(P_Ie,e),\quad
 \widehat Q(e)=(J_Ie,0),\quad
 \widehat\lambda=\lambda\oplus0.
\end{equation}
Both $\widehat P$ and $\widehat Q$ are saturated injections:
the second-coordinate projection is a left inverse for the former,
and $J_I$ is a coordinate inclusion for the latter.
The two identities \eqref{eq:lambda-structure} persist.
Projection to $L$ is a linear morphism of scattering seed data.
Walls are cylinders in the added directions, and the theta function
with label $(a,0)$ has terms $(a+P_Ie,e)$. One sees this directly by
lifting a broken line with a prescribed auxiliary endpoint: its
projected path and all bend choices determine its auxiliary pieces
uniquely. Positivity and the injectivity of $P_I$ preserve its finite
support. Formula~\eqref{eq:weight-difference} is unchanged, since
$\widehat\lambda(p,z)=(\lambda p,0)$. We may therefore work in this
enlargement and project back.

For a generic endpoint $p$, let $\theta_{a,p}$ be the expansion obtained
from broken lines with initial exponent $a$ and endpoint $p$, and let
$m_\gamma$ be the final exponent of such a line $\gamma$.
The positive-chamber expansion is $\theta_a$.
The basepoint identity \cite[Lemma~5.17]{CMMM26} is
\begin{equation}\label{eq:basepoint-valuation}
 \val_{\lambda p}(\theta_a)
 =\val_{\lambda p}(\theta_{a,p})
 =\inf_{\substack{\gamma\text{ with initial exponent }a\\
                  \text{and endpoint }p}}
       m_\gamma^{\mathsf T}\lambda p.
\end{equation}
For $p\in U$ the left side is $a^{\mathsf T}\lambda p$.
The straight broken line has final exponent $a$, so it attains
this infimum. By \cite[Lemmas~5.12 and~5.14]{CMMM26}, a minimizing
line is transpose-taut: at a transverse crossing from a nontrivial
wall's negative side to its positive side, it takes the largest
available bend. Thus the straight line can make no such crossing.

Put
\[
 W=U\cap\{a+b:b_i>0\text{ for every }i\in I\}.
\]
This is nonempty, open and convex, with $a\in\overline W$. Suppose a
nontrivial conical wall with positive normal charge $d$ contains a
point $r=a+b\in W$. Its normal in the exponent space is $J_Id$,
so $r_I\cdot d=0$ and
\[
 a_I\cdot d=-b_I\cdot d<0.
\]
For $s>1$ sufficiently close to one, $p=a+sb$ is still in $W$.
The backward extension of the zero-bend line ending at $p$ is
$p+ta$, $t\geq0$. At $t=s-1$ it passes through $sr$, which belongs
to the wall by conicality. Before reaching $p$, the forward line
crosses from the negative side to the positive side: its endpoint
has pairing $(s-1)b_I\cdot d>0$, whereas its far end has negative
pairing. The crossing is transverse. A generic perturbation of $r$
within the wall and of $p$ avoids joints and preserves these strict
inequalities. Transpose-tautness now requires a nonzero bend,
contradicting the zero-bend choice. Hence $W$ contains no essential
wall. Being open, it contains no point of the closure of their union.

Choose the cylindrical representative of the frozen diagram, pulled
back from $\R^I$; its wall normals depend only on the $I$-coordinates.
The projection $V$ of $W$ is open and convex. If it met the closure
of a reduced wall, $W$ would meet its cylindrical preimage. Thus
$V$ has the asserted disjointness, and $a_I\in\overline V$.
\end{proof}

\subsection{Two ways to obtain one reachable chamber}

\begin{lemma}\label{lem:dense-consumer}
If the reachable $g$-vector fan of $Q_t[I]$ is dense, the vector $a_I$
in Lemma~\ref{lem:wall-free} lies in a single reachable cluster cone.
\end{lemma}
\begin{proof}
The open set $V$ meets the support of the fan. After a small
perturbation inside $V$, it meets the interior of a maximal reachable
cone $C$. Every facet of $C$ carries its nontrivial exchange wall
\cite[Proposition~4.9(3)]{DM21}; hence $\partial C$ belongs to the
closed wall support. If any point of $V$ lay outside $\Int C$, the
segment to an interior point of $V\cap C$ would meet $\partial C$
inside $V$, a contradiction. Thus $V\subseteq\Int C$, and
$a_I\in\overline V\subseteq C$.
\end{proof}

\begin{lemma}\label{lem:acyclic-consumer}
If $Q_t[I]$ is acyclic, the conclusion of
Lemma~\ref{lem:dense-consumer} holds.
\end{lemma}
\begin{proof}
Let $A=\C Q_t[I]$. We use right $A$-modules. For a weight $\theta$,
a nonzero module is semistable if its total weight is zero and
every submodule has weight at most zero; it is stable if every
proper nonzero submodule has strictly negative weight.
Semistability is equivalent to Asai's nonnegative quotient
convention. In comparing
with the left-module convention in Bridgeland's construction, we use
the opposite quiver as in \cite[Section~7.1]{DM21}, keeping the same
stability weight. Thus the initial projective
cone corresponds to the initial positive $g$-chamber.
We identify its closed stability-wall support with
the closed essential cluster-wall support. Here the closed stability
support means the closure of the set of weights admitting a nonzero
semistable $A$-module.

The acyclic stability/scattering comparison is the corrected form
of \cite[Theorem~1.5 and Section~11.7]{Bridgeland17}. Its
nondegeneracy hypothesis is met by the following framing.
Let $B=(b_{ij})_{i,j\in I}$ be the principal matrix of $Q_t[I]$.
Attach one source to each vertex, giving the extended skew matrix
\[
 \begin{pmatrix}B&-\mathrm{Id}\\ \mathrm{Id}&0\end{pmatrix}.
\]
The resulting quiver is still acyclic and this matrix is invertible.
Quotient the positive-charge Lie algebra by all charges with a
positive added coordinate. The surviving representations have
dimension vector $(d,0)$ and have exactly the subobjects of the
original $A$-representations. Thus their semistability conditions and
their wall functions are unchanged.

In the decomposition $L=\Z^I\oplus\Z^{J\sqcup F}$, write
$P_I=\binom{B}{C}$. Freezing the framing vertices gives the
principal-coefficient matrix $P^{\rm prin}=\binom{B}{\mathrm{Id}}$.
The coefficient map
\[
 \Phi:\Z^I\oplus\Z^I\longrightarrow L,\qquad
 \Phi(u,w)=(u,Cw)
\]
satisfies $\Phi P^{\rm prin}=P_I$ and preserves every wall normal
$d\in\N^I$. It sends a charge monomial of degree $d$ to $x^{P_Id}$.
Injectivity of $P_I$ keeps distinct charges distinct and preserves
nonconstant wall functions. The walls in both diagrams are
cylindrical in the frozen directions, so their essential supports
have the same projection to $\R^I$.

For completeness, a semistable object has a stable Jordan--H\"older
factor of dimension $d$. Its strict stability inequalities remain
strict under small generic perturbations within $d^\perp$; only
finitely many subdimension vectors are involved. At such a generic
weight, the stable representation of dimension $d$ gives a nonzero
primitive cohomological Donaldson--Thomas invariant by
\cite[Proposition~6.14]{DM21}. Choose the smallest charge $e$ on the
ray of $d$ with this property. The same proposition makes its
invariant a nonzero polynomial $f_e(v)\in\N[v^{\pm1}]$, so
$f_e(1)>0$. This first charge cannot be cancelled by higher charges.
Its exponent and normal are nonzero, hence its integrated
wall-crossing automorphism is nontrivial. Thus the original
semistable weight belongs to the closure of essential walls.
The reverse inclusion follows from the stability construction.
Taking closures gives the claimed equality of supports.

For a finite-dimensional algebra, a two-term complex of projectives
is concentrated in degrees $-1,0$. It is presilting if its morphisms
to every positive shift vanish; it is silting if it is presilting
and its shifts, triangles and direct summands generate the bounded homotopy category
of projectives. It is basic if its indecomposable summands are
pairwise nonisomorphic.
For an object $T$, $\ad T$ is the category of direct summands of
finite direct sums of $T$. In a $2$-Calabi--Yau category,
a cluster-tilting object satisfies
$\ad T=\{X:\Ext^1(T,X)=0\}$.
Asai's chamber theorem identifies every connected component of
$K_0(\operatorname{proj}A)_\R$ minus this closed wall support with
the interior of a basic two-term silting cone
\cite[Theorem~3.17]{Asai21}. Since $V$ is convex, it is
contained in one such chamber. For a finite acyclic quiver, the
hereditary cluster correspondence identifies these cones with
cluster-tilting cones; all cluster-tilting objects are connected
to the initial one by finite mutations
\cite[Proposition~3.5]{BMRRT06},\cite[Theorem~4]{CK06}.
The coefficient/index correspondence retains the mutable
$g$-coordinates \cite{FK10}. Therefore this is one reachable cluster
cone $C$, and again $a_I\in\overline V\subseteq C$.
\end{proof}

\subsection{Components, the actual simple class, and denominators}
\begin{proof}[Proof of Theorem~\ref{thm:support}]
In each mutation-acyclic component first perform a finite
acyclicizing word, using only that component. Different components
have no principal arrows between them; mutation in one cannot
create an arrow to another. These words therefore coexist in the
full seed and fix $J\cup F$.

In the resulting reachable seed, let $a$ denote the full leading
degree of $[S]$ and apply Theorem~\ref{thm:strict}.
Its strong commutation with $J$ is unchanged, so
Lemma~\ref{lem:newton} and the freezing argument apply again.
Fix a component $K$ of $I$. In the positive-charge completion retain
the charges $e$ with $e_{I\setminus K}=0$. Charges add under brackets
and at broken-line bends. The retained terms therefore form exactly
the theta function with label $a$ for the diagram whose mutable
vertices are $K$. Its support is a subset of the finite support
obtained after freezing $J$. A retained nonleading charge satisfies
$a_K\cdot e=a_I\cdot e<0$. Lemmas~\ref{lem:wall-free},
\ref{lem:dense-consumer} and~\ref{lem:acyclic-consumer} provide a
reachable cone containing $a_K$.

The principal exchange entries between distinct components are zero.
In the mutation formula an entry between them can change only
through a product containing one of these zero entries. It therefore
stays zero, and the component words concatenate to a word in the full
seed. After freezing $J$, the $g$-matrix on the $I$-coordinates is
block diagonal, with one block for each component.
In $g$-matrix mutation, sign coherence makes the
changed column equal to its negative plus an integral combination
of the other columns; those columns stay fixed. Thus each mutation
multiplies the determinant by $-1$. Starting from the identity
matrix, every component block is unimodular. Hence the nonnegative real coordinates of the integral
vector $a_K$ in its cone are nonnegative integers.
Choose the corresponding nonnegative monomial $N$ in the terminal
$I$-variables. Its full degree $h$ has $h_I=a_I$ and retains the
coordinates in $J\cup F$. Set
\[
 c=a-h;\qquad c_I=0.
\]
In the theta algebra $x^cN$ has label $a$ after freezing $J$.
To identify it with the actual simple, choose a nonnegative
monomial $D=x^d$ in $J\cup F$ such that $d+c\geq0$.

The product $D[S]$ is the class of a simple module, because all
its tensor factors strongly commute. Its normalized quantum class has full degree
$d+a$. The product $x^{d+c}N$ is a nonnegative monomial in the
terminal full seed, hence another simple class of the same full
degree $d+a$. Uniqueness of the common triangular basis element
with that degree identifies these two classes. Cancellation in
the ambient field gives
\[
 [S]=x^cN.
\]
This equality initially permits negative exponents in $J\cup F$.
Lemma~\ref{lem:nonnegative-monomial}, applied in the terminal full
seed, makes every exponent nonnegative. The constructed path
mutates vertices in $I$ and fixes $J\cup F$.
\end{proof}

\section{Unit defects and the high-defect subquiver}\label{sec:unit}

\subsection{Tensor products of defect one}
We recall the exact $R$-matrix properties required here. For simple
objects, $\dd$ is symmetric and nonnegative. If $T$ is a simple
subquotient of $U\otimes V$, then
\begin{equation}\label{eq:subquotient-defect}
 \dd(W,T)\leq\dd(W,U)+\dd(W,V).
\end{equation}
It is additive in a tensor product which is simple. If $U,V$ are real
and $\dd(U,V)=1$, their tensor product has length two, with simple
factors
\[
 T_+=\hd(U\otimes V),\qquad T_-=\hd(V\otimes U).
\]
Here $\hd$ denotes the head, the largest semisimple quotient.
Both factors are real and strongly commute with $U$ and $V$.
These facts are the invariant and real-head results of
\cite[Section~2.6 and Lemmas~2.26--2.29]{KKOP24}; the additivity
statement is also \cite[Lemma~3.10]{KKOP20}.

Two consequences are useful. First, the two factors strongly commute
with one another, since
\[
 0\leq\dd(T_+,T_-)
 \leq\dd(T_+,U)+\dd(T_+,V)=0.
\]
Second, if $U=P_j$ belongs to a fixed seed, then
\begin{equation}\label{eq:coordinate-drop}
 \dd(P_i,T_\pm)\leq\dd(P_i,V)\quad(i\in M),
 \qquad\dd(P_j,T_\pm)=0.
\end{equation}
The first inequality uses \eqref{eq:subquotient-defect} and
$\dd(P_i,P_j)=0$. The reference seed stays fixed in this formula.

\begin{lemma}[Reconstruction]\label{lem:reconstruction}
Fix a reachable seed $t$, let $X$ be the simple module represented
by one of its mutable variables,
and let $S$ be real with $\dd(X,S)=1$. If the two factors of
$X\otimes S$ are reachable, then $S$ is reachable. If $Z$ is a set
of variables of this same seed strongly commuting with $S$, a
witnessing path starting at $t$ can be chosen to fix $Z$.
\end{lemma}
\begin{proof}
Write $S_+,S_-$ for the two factors. They strongly commute with
each other, with $X$, and with every variable in $Z$ by
\eqref{eq:coordinate-drop}. Factor their reachable cluster monomials
into cluster variables. Additivity and nonnegativity of $\dd$ show
that all variables in these two factorizations, together with $X$
and $Z$, pairwise strongly commute.

For two variables in this collection, let $A,B$ be their normalized
quantum classes, with full leading degrees $\alpha,\beta$ in one reachable
seed. Their tensor product is simple. Positivity and comparison of
leading terms give
\[
 AB=v^{\Lambda(\alpha,\beta)}L_{\alpha+\beta},\qquad
 BA=v^{-\Lambda(\alpha,\beta)}L_{\alpha+\beta}.
\]
The Poisson bracket induced by the quantum torus is consequently
\[
 \{A|_{v=1},B|_{v=1}\}
 =\left.\frac{AB-BA}{v-v^{-1}}\right|_{v=1}
 =\Lambda(\alpha,\beta)(A|_{v=1})(B|_{v=1}).
\]
The quotient is taken in the integral Laurent form before
specialization. Thus the variables are pairwise log-canonical,
meaning that their Poisson brackets are scalar multiples of their
products. The pairwise and finite compatibility results
\cite[Theorem~4.26(i)--(ii) and Lemma~4.18]{Cao24} imply that any
finite set of pairwise log-canonical mutable variables lies in one
cluster. Thus all mutable variables in the collection belong to one
reachable seed $T$. Frozen variables occur in every seed.
The seeds $t$ and $T$ both contain $Z$;
the fixed-face connectivity theorem
\cite[Theorem~6.2]{CaoLi20} gives a finite path between them fixing
$Z$.

Put $x=[X]$ and write the actual length-two identity in $T$ as
\begin{equation}\label{eq:two-monomials}
 x[S]=x^a h+x^b s,\qquad a,b\geq0,
\end{equation}
where $h,s$ are nonnegative monomials in the other variables of $T$.
Let $xx^*=F=M_++M_-$ be the exchange relation at $x$ in this seed.
If both $a,b$ were positive, division of
\eqref{eq:two-monomials} by $x$ would express the simple class $[S]$
as a sum of two simple classes, a contradiction. If $a=0<b$, then
in the adjacent seed
\[
 [S]=\frac{h}{F}x^*+sF^{b-1}(x^*)^{1-b}.
\]
The two displayed powers of $x^*$ are different. Laurentness
therefore requires $h/F$ to be a Laurent polynomial in the other
variables. This is impossible because $F$ is a nonunit binomial
and $h$ is a Laurent unit. The case $b=0<a$ is identical. Hence
$a=b=0$.

It follows that
\begin{equation}\label{eq:FQ}
 [S]=x^*Q,\qquad FQ=h+s,
\end{equation}
where $Q$ is Laurent in the variables other than $x^*$.
Lemma~\ref{lem:positive-laurent} shows that its coefficients are
nonnegative integers. If $A,B$ are finite nonempty subsets of a
free abelian group, then
\begin{equation}\label{eq:sumset}
 |A+B|\geq |A|+|B|-1.
\end{equation}
To see this, choose a real linear functional injective on the
finite sums in question. Order the elements of both sets by this
functional, and consider the strictly increasing chain of sums
obtained first by running through the first set with the smallest
element of the second, and then through the second with the largest
element of the first. It has the asserted length.

There is no cancellation in $FQ$. Since $F$ has two support points
and $h+s$ has at most two, \eqref{eq:sumset} forces $Q$ to be a
single monomial. Its coefficient is one by \eqref{eq:FQ}. The two
exchange monomials $M_+,M_-$ have coordinatewise minimum exponent
zero. Thus every exponent of $Q$, including every frozen exponent,
is
\[
 \min\{\operatorname{exp}_i h,\operatorname{exp}_i s\}\geq0.
\]
Therefore $[S]$ is a nonnegative monomial in $\mu_xT$. Finally,
$X\notin Z$ because $\dd(X,S)=1$, so the last mutation also fixes
$Z$.
\end{proof}

\subsection{A finite recursion with a fixed core}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $t$ and $H=H_t(S)$ for the whole argument, and put
\[
 Z=\{j\in M:\dd(P_j,S)=0\},\qquad
 U=\{j\in M:\dd(P_j,S)=1\}.
\]
We construct a binary recursion on real simple objects $C$ obtained
from $S$. At every node all the defects against this same fixed
seed are bounded above by those of $S$.

If $\dd(P_j,C)=1$ at some $j\notin H$, replace $C$ by the two real
simple factors of $P_j\otimes C$. Formula~\eqref{eq:coordinate-drop}
shows that all fixed defects are nonincreasing and that the selected
coordinate becomes zero in both children. A zero coordinate can
never become positive later. Thus the integer
\[
 u(C)=\bigl|\{j\notin H:\dd(P_j,C)=1\}\bigr|
\]
strictly decreases along each branch. Every branch has length at
most $|U|$, so the recursion has finitely many nodes.

At a leaf $C$, all coordinates outside $H$ have defect zero.
Apply Theorem~\ref{thm:support} with $I=H$. Its hypotheses concern
the fixed quiver $Q_t[H]$, and remain valid even if some defects
inside $H$ have also become zero. The leaf is reachable by a path
fixing $M\setminus H$, in particular fixing $Z$.
Apply Lemma~\ref{lem:reconstruction} upward through the finite tree.
Every parent becomes reachable, with $Z$ fixed, and the root is
$S$. This proves the theorem.
\end{proof}

\subsection{Finite mutation type and the four windows}
\begin{proof}[Proof of Corollary~\ref{cor:finite-mutation}]
A $c$-vector is a column of the coefficient part of a seed's
extended exchange matrix with principal coefficients.
A reddening sequence is a finite mutation sequence whose terminal
$c$-vectors are all componentwise nonpositive.
Injective reachability supplies such a sequence for the full
original quiver. Existence of a reddening sequence is mutation
invariant and passes to induced subquivers
\cite[Theorem~3.1.3 and Corollary~3.2.2]{Muller16}.
Hence every component of $Q_t[H_t(S)]$ has a reddening sequence.
Its terminal $g$-vectors are $-\mathbf e_i$, up to a permutation
\cite[Theorem~1.3.1(2)]{Muller16}.

The classification of dense reachable $g$-fans in finite mutation
type \cite[Corollary~1.2]{PY23} leaves the
following cases to consider. The $m$-Kronecker quiver $K_m$ has
two vertices joined by $m$ parallel arrows. For $m\geq3$ it is
acyclic and is covered by that alternative in
Theorem~\ref{thm:main}. A closed once-punctured surface quiver has
its reachable fan in a proper half-space. This is incompatible
with reddening, which puts both coordinate orthants in the reachable
fan. A defining linear functional for such a half-space would have
to be nonnegative on both $\mathbf e_i$ and $-\mathbf e_i$ for every
$i$, and would therefore be zero. The half-space could not be proper.
For $X_7$, Seven's positive radical vector can be written
$u=\sum_i a_i c_i$ in every reachable $c$-basis, with $a_i>0$
\cite[Proposition~2]{Seven14}. At an all-red seed every $c_i$
is componentwise nonpositive, which would make $u$ nonpositive.
This contradicts $u>0$ and excludes a reddening sequence for $X_7$.
The density case $X_6$ is proved
in Theorem~\ref{thm:x6-density} below. Every remaining
component therefore satisfies one of the two alternatives of
Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tubular}]
For the standard windows, the principal H--L quivers and their
mutation classes are as follows:
\begin{center}
\begin{tabular}{cc}
\toprule
Window & Mutation type\\
\midrule
$(D_4,2)$ & $E_6^{(1,1)}$\\
$(A_3,3)$ & $E_7^{(1,1)}$\\
$(A_2,5)$ & $E_8^{(1,1)}$\\
$(A_5,2)$ & $E_8^{(1,1)}$\\
\bottomrule
\end{tabular}
\end{center}
The initial quivers are the square-product quivers of
\cite[Sections~13.1--13.2]{HL10}; their displayed mutation types
are identified in \cite[Remark~12.9 and Figure~29]{FST08}.
The reachable $g$-fans of these three tubular mutation types are
dense by \cite{PY23}. Apply Theorem~\ref{thm:support} with $I=M$
to obtain reachability of every real simple in each listed window.
\end{proof}

\section{The exceptional quiver \texorpdfstring{$X_6$}{X6}}
\label{sec:x6}

Throughout this section the cluster $g$-vector fan has principal
coefficients and one prescribed initial seed.

\begin{theorem}\label{thm:x6-density}
If $B$ is a skew-symmetric exchange matrix of mutation type $X_6$, the
union of its reachable cluster $g$-vector cones is dense in $\R^6$.
\end{theorem}

The finite polyhedral calculation is proved below and implemented
in full in Appendix~\ref{app:x6-certificate}.

\subsection{The root and its negative leaf half-space}

Use the label order
\[
 (a_1,a_2,b_1,b_2,s,t)=(0,1,2,3,4,5)
\]
and the convention that $b_{ij}>0$ counts arrows $i\to j$.
The centered matrix is
\begin{equation}\label{eq:x6-matrix}
 B_0=\begin{pmatrix}
 0&0&2&0&0&-1\\
 0&0&0&2&0&-1\\
 -2&0&0&0&0&1\\
 0&-2&0&0&0&1\\
 0&0&0&0&0&-1\\
 1&1&-1&-1&1&0
 \end{pmatrix}.
\end{equation}
Thus the arrows are $a_i\rightrightarrows b_i\to t\to a_i$ and
$t\to s$. This is obtained from the quiver in
\cite[Section~9.4.1]{GLFS16} by mutation at its vertex~5; the numbered
vertices $(1,2,3,4,5,6)$ there correspond to
$(a_1,a_2,b_1,b_2,s,t)$ here. In particular it is the exceptional
quiver, and $s$ is a sink.
Here the arrows record morphisms between the additive projectives;
when a Jacobian or endomorphism algebra is written with the opposite
Gabriel-quiver convention, take the corresponding opposite algebra
and left/right module convention. The index transformation
\eqref{eq:x6-tropical} below fixes the convention used in this section.
The opposite arrow convention gives the same mutation class: reverse
$B_0$, interchange $a_i$ with $b_i$ for both $i$, and mutate the
leaf $s$ to recover $B_0$.

Let $\mathscr F$ be the union of the cluster cones rooted at
\eqref{eq:x6-matrix}, and put $Z=\overline{\mathscr F}$. The
nondegenerate potential of \cite[Section~9.4.1]{GLFS16} is
Jacobi-finite, meaning that its Jacobian algebra is finite-dimensional,
by \cite[Lemma~9.7 and its proof]{GLFS16}. Its generalized cluster
category gives a Hom-finite $2$-Calabi--Yau model.
Write $T=\bigoplus_iT_i$ for the canonical cluster-tilting object and
$\Sigma$ for suspension. The arrows above record irreducible maps
$T_i\to T_j$. For an approximation triangle
$T^1\to T^0\to X\to\Sigma T^1$, where $T^0,T^1\in\ad T$
and $T^0\to X$ is a right $\ad T$-approximation, the index is
\[
 \ind_T(X)=[T^0]-[T^1]\in\Z^6
\]
in the basis $[T_i]$. Here a right approximation means that every
map from a summand of a finite sum of $T$ factors through it.
Reachable cluster-tilting objects correspond to ordinary clusters, with
indices equal to $g$-vectors
\cite[Theorems~4.2--4.3]{Yurikusa20}.

We make the coordinate changes explicit.
At a mutation $k$, the matrix changes by
\begin{equation}\label{eq:x6-matrix-mutation}
 b'_{ij}=\begin{cases}
 -b_{ij},&i=k\text{ or }j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+
             -[-b_{ik}]_+[-b_{kj}]_+,&i,j\ne k.
 \end{cases}
\end{equation}
On the region $\sigma g_k\geq0$, where $\sigma\in\{1,-1\}$,
the coordinate change for an index is
\begin{equation}\label{eq:x6-tropical}
 g'_k=-g_k,\qquad
 g'_i=g_i+[-\sigma b_{ki}]_+g_k\quad(i\ne k).
\end{equation}
The formulas agree when $g_k=0$. The index mutation theorem
\cite[Section~3]{DK08}, together with sign coherence for summands of
a rigid object, shows that this map sends each reachable cluster cone
onto the corresponding cone in the new root coordinates. Its inverse
is mutation at $k$ with the new matrix. Thus it is an integral
piecewise-linear homeomorphism of the whole real vector space.

A \emph{return word} is a mutation sequence followed by a permutation
$p=(p_0,\ldots,p_5)$ for which the readout matrix
$(b_{p_i p_j})_{i,j}$ is again $B_0$. Its readout on vectors is
$(g_{p_i})_i$. Each return word preserves $\mathscr F$ and $Z$:
the two roots are connected by the word, and their ordinary cluster
patterns have the same labeled matrix after readout.

\begin{lemma}\label{lem:x6-halfspace}
The half-space $\{g_s\leq0\}$ is contained in $Z$.
\end{lemma}

\begin{proof}
Let $P_i$ be the projectives of the Jacobian model corresponding to
$T_i$, with the convention
$\Hom(P_i,P_j)=\Hom(T_i,T_j)$. Since $s$ is a sink,
\begin{equation}\label{eq:x6-sink-hom}
 \Hom(P_s,P_j)=0\qquad(j\ne s).
\end{equation}
Indeed, in a finite-dimensional basic algebra the radical is nilpotent
and is generated by representatives of irreducible maps. A nonzero
radical map starting at $P_s$ would therefore begin with an arrow
leaving $s$.

Let $\mathcal P_{\mathrm{old}}$ be the full additive subcategory on
the five projectives $P_j$, $j\ne s$. Its endomorphism algebra is the
Jacobian algebra of the quiver obtained by deleting $s$. No path
between old vertices can pass through $s$, and the potential has no
cycle through $s$. By \cite[Section~9.4.1]{GLFS16}, this is the
quiver with potential of an annulus with one puncture and one marked
point on each boundary component.

Let $U$ be a basic two-term silting complex over this old algebra,
viewed as a complex in the full projective category. The embedding of
homotopy categories on these complexes is fully faithful: all terms
and all chain homotopies use the same old projectives. Hence
$\Hom(U,U[1])=0$. Furthermore,
\[
 \Hom(P_s[1],U[1])=\Hom(P_s,U)=0,
 \qquad \Hom(U,P_s[2])=0.
\]
The first vanishing follows from \eqref{eq:x6-sink-hom}, and the
second from the degrees $-1,0$ of $U$. Higher positive shifts also
give zero. Thus $P_s[1]\oplus U$ is a two-term presilting complex
with six nonisomorphic indecomposable summands. It is silting by
\cite[Proposition~3.3(b)]{AIR14}.

This construction preserves actual paths. The old identity complex
plus $P_s[1]$ corresponds to the leaf neighbor
$\bigoplus_{j\ne s}T_j\oplus\Sigma T_s$: the left approximation
of $T_s$ by the other summands is zero. Two adjacent old silting
objects have four summands in common, so their lifts have five and
are adjacent full silting objects
\cite[Corollary~3.8(b), Theorem~4.7 and Corollary~4.8]{AIR14}.
Consequently every old reachable cone, together with the negative
$s$-ray, lies in $\mathscr F$.

The index of each lifted old summand has $s$-coordinate zero, since
both projective terms are old, while $\ind(P_s[1])=-\mathbf e_s$.
The ordinary rooted fan of the punctured annulus is dense in
$\R^5$ by \cite[Theorem~1.2]{Yurikusa20}. Taking its product with
$\R_{\leq0}\mathbf e_s$ and then its closure proves the assertion.
\end{proof}

\subsection{Return words and normalization}

The following table specifies all return words used below. Mutations
within a word, and concatenated words in the finite comparison, are
executed from left to right. The last column gives the readout order.
\begin{center}
\small
\begin{tabular}{lll}
\toprule
Word & Mutation sequence & Readout\\
\midrule
$\alpha_1$ & $0$ & $2,1,0,3,4,5$\\
$\alpha_1^{-1}$ & $2$ & $2,1,0,3,4,5$\\
$\alpha_2$ & $1$ & $0,3,2,1,4,5$\\
$\alpha_2^{-1}$ & $3$ & $0,3,2,1,4,5$\\
$\beta_1$ & $5,2,1,0,1$ & $3,2,4,5,0,1$\\
$\beta_1^{-1}$ & $5,4,5,1,3$ & $4,5,1,0,2,3$\\
$\beta_2$ & $5,3,0,1,0$ & $3,2,5,4,1,0$\\
$\beta_2^{-1}$ & $5,4,5,0,2$ & $5,4,1,0,3,2$\\
$F$ & $4,2,5,0,3,1,2,0,5,3$ & $1,5,0,2,4,3$\\
$F^{-1}$ & $5,1,2,3,0,5,2,1,3,4$ & $2,0,3,5,4,1$\\
\bottomrule
\end{tabular}
\end{center}
Applying \eqref{eq:x6-matrix-mutation} verifies $B=B_0$ after
each readout. An inverse word can also be checked by reversing the
mutation sequence and applying the inverse readout permutation.

Write a vector as $g=(x,z,y,w,r,c)$. The word $\alpha_1$ preserves
$z,w,r$ and acts by
\begin{equation}\label{eq:x6-pair}
 (x,y)\longmapsto(y+2\min(x,0),-x),\qquad
 c\longmapsto c+\max(x,0).
\end{equation}
Its inverse sends
$(x,y,c)$ to $(-y,x+2\max(y,0),c+\min(y,0))$;
the second pair has the same
formulas. Each pair can be brought, in finitely many steps, either
to the closed nonnegative quadrant or to the exceptional ray
$(-u,u)$ with $u>0$. To see this in the only potentially persistent
region $x<0<y$, put $h=x+y$. While the region persists, a forward
step replaces $x$ by $x+h$ and an inverse step replaces $y$ by
$y+h$. If $h>0$, forward iteration leaves the region for the
nonnegative quadrant; if $h<0$, inverse iteration leaves it for
the nonpositive quadrant. Two inverse steps take a pair in the
nonpositive quadrant to the nonnegative quadrant. The other mixed
quadrant enters the nonpositive quadrant after one forward step.
The same formulas handle the axes. If $h=0$ and $x<0<y$, the
pair is exactly the fixed exceptional ray.

Suppose $Z\ne\R^6$. Its open complement contains a rational point.
Since $Z$ is invariant under positive scaling, choose an integral
point $\theta\notin Z$. Every return word sends it to an integral
point outside $Z$. Lemma~\ref{lem:x6-halfspace} implies that its
leaf coordinate is always a positive integer. Choose a return image
for which this integer $r$ is least. Normalize its two pairs by
\eqref{eq:x6-pair}; the leaf coordinate stays minimal.

The simultaneous interchange of the two pairs preserves $B_0$ and
the rooted fan. Up to this interchange, the normalized point belongs
to one of five sectors. We describe these using parameters
$q=(q_0,\ldots,q_5)$, with $q_j\geq0$ for $j\in J$ and $q_j=0$
otherwise. In the table $g=Aq$ and the last column lists the
parameters that must be strictly positive.
\begin{center}
\small
\begin{tabular}{llll}
\toprule
Sector & $J$ & $Aq=(x,z,y,w,r,c)$ & Strict\\
\midrule
$NN$ & $0,1,2,3,4,5$
 & $(q_0,q_1,q_2,q_3,q_4,-q_5)$ & $q_4,q_5$\\
$LN^-$ & $0,1,3,4,5$
 & $(-q_0,q_1,q_0,q_3,q_4,-q_5)$ & $q_0,q_4$\\
$LN^+$ & $0,1,3,4,5$
 & $(-q_0,q_1,q_0,q_3,q_4,q_5)$ & $q_0,q_4$\\
$LL^-$ & $0,1,4,5$
 & $(-q_0,-q_1,q_0,q_1,q_4,-q_5)$ & $q_0,q_1,q_4$\\
$LL^+$ & $0,1,4,5$
 & $(-q_0,-q_1,q_0,q_1,q_4,q_5)$ & $q_0,q_1,q_4$\\
\bottomrule
\end{tabular}
\end{center}
In $NN$ a nonnegative center would already put $g$ in the initial
cluster cone, so $c<0$. The common boundary $c=0$ of the other
sectors is deliberately included in both signs.

\subsection{The closed polyhedral calculation}

For vectors $v_1,\ldots,v_k$, write
$\operatorname{cone}(v_1,\ldots,v_k)
=\{\sum_i a_iv_i:a_i\in\R_{\geq0}\}$.
Set
\begin{equation}\label{eq:x6-rays}
 D_0=(0,0,0,0,2,-1),\quad
 K_1=(-1,0,1,0,0,0),\quad K_2=(0,-1,0,1,0,0).
\end{equation}
For a word $v$, write $r_v(g)$ for the leaf coordinate after executing
$v$. We use the following six comparisons, in the displayed order:
\begin{equation}\label{eq:x6-six}
 \begin{gathered}
 \alpha_1\beta_1^{-1},\quad \alpha_2\beta_1,\quad
 \alpha_2\beta_2^{-1},\quad \alpha_1\beta_2,\\
 \alpha_2^{-1}F,\qquad \alpha_2^{-1}F^{-1}.
 \end{gathered}
\end{equation}

\begin{lemma}\label{lem:x6-finite}
If a point in one of the five sectors satisfies $r_v(g)\geq r$
for every word in \eqref{eq:x6-six}, then it belongs to
$\operatorname{cone}(D_0,K_1,K_2)$.
\end{lemma}

\begin{proof}
Here is a finite calculation over exact rational numbers that proves
the assertion on the entire real parameter cones. Its cells are
pointed cones in
$V_J=\{q:q_j=0\text{ for }j\notin J\}$, together with the fixed
strict coordinate conditions in the preceding table.

Represent a closed cell by a pair $(H,R)$: $H$ is a list of row
vectors defining inequalities $h\cdot q\geq0$, and $R$ is its set
of primitive integer extreme rays. Initially $H$ consists of the
six coordinate rows and $R=\{\mathbf e_j:j\in J\}$. A state during a word
also contains a matrix $G$ whose rows are the six current linear
coordinate forms, so the current vector is $Gq$. At the start of
each comparison set $G=A$ and $B=B_0$.

For clarity, first specify the clipping operation
$\mathcal H((H,R),l)$, which intersects the cell with
$l\cdot q\geq0$. If all $l\cdot u$, $u\in R$, are nonnegative,
the cell is unchanged. Otherwise append the row $l$ to $H$ and form
the following finite set of candidate rays:
\begin{equation}\label{eq:x6-clip}
 \begin{split}
 R_{\mathrm{raw}}={}&\{u\in R:l\cdot u\geq0\}\\
 &{}\cup\{(-l\cdot v)u+(l\cdot u)v:
       u,v\in R,\ l\cdot u>0>l\cdot v\}.
 \end{split}
\end{equation}
Normalize each nonzero candidate by the positive greatest common
divisor of its coordinates. Keep a candidate $u$ precisely when the
rows of $H$ vanishing on $u$, restricted to the columns in $J$,
have rank $|J|-1$. Compute this rank by Gaussian elimination over
$\Q$. If no ray remains, the cell contributes no point satisfying
the strict conditions. In particular, when all evaluations are
nonpositive and some are zero, the zero-evaluation face is retained.

This operation is exact. Indeed, write a point of the original cone
as a nonnegative combination of rays. If its $l$-value is
nonnegative, the negative $l$-contributions can be paired with
portions of the positive contributions until they are exhausted.
Each pairing gives a nonnegative multiple of a crossing vector in
\eqref{eq:x6-clip}; the unused parts have nonnegative $l$-value.
This proves that $R_{\mathrm{raw}}$ generates the intersection.
For a nonzero vector in a pointed polyhedral cone, the dimension
of its smallest face is $|J|$ minus the rank of its tight
inequalities. Indeed, at a relative interior point of that face the
tight rows vanish and every other defining inequality is strict.
A sufficiently small neighborhood in their common kernel still
satisfies the strict inequalities, so this kernel is the face's
linear span. This proves the dimension formula.
The rank test therefore retains exactly the extreme
rays, including when the cone is contained in a proper subspace.

Discard a cell if, for one of the marked strict coordinate rows
$h$, every retained ray satisfies $h\cdot u=0$. Conversely, if
each marked row is positive on some retained ray, summing one such
ray for each row gives a point satisfying all strict conditions:
all those coordinate rows remain nonnegative throughout. Thus the
strict-feasibility test is exact.

At a pivot $k$ put $l=G_k$. Split a state into the two clips
$\mathcal H((H,R),\sigma l)$, $\sigma=1,-1$, and apply the
strict-feasibility test. On each surviving branch replace the rows
by
\begin{equation}\label{eq:x6-linear-update}
 G'_k=-l,\qquad G'_i=G_i+[-\sigma b_{ki}]_+l\quad(i\ne k),
\end{equation}
and update $B$ by \eqref{eq:x6-matrix-mutation}. Readouts permute
the rows of $G$ and both indices of $B$. After the whole comparison
word, clip once more by the row $G_4-A_4$, encoding $r_v-r\geq0$.
Retain this closed cell, reset $G=A$, and process the next comparison.
At every pivot the two closed branches agree on their common wall,
so no sign wall is omitted.

To remove repetitions, states may be identified when their ray sets
are identical and their maps agree on every generating ray. At the
end of a comparison only identical ray sets are identified.
Thus every operation
preserves exactly the required union, with the original strict
conditions.
The result of applying it is
\begin{center}
\small
\begin{tabular}{lll}
\toprule
Sector & Numbers of cells after the six comparisons
 & Final extreme rays\\
\midrule
$NN$ & $16,30,18,1,1,1$ & $D_0$\\
$LN^-$ & $10,17,1,1,1,1$ & $D_0,K_1$\\
$LN^+$ & $4,0,0,0,0,0$ & none\\
$LL^-$ & $4,4,4,4,2,1$ & $D_0,K_1,K_2$\\
$LL^+$ & $2,2,2,2,2,0$ & none\\
\bottomrule
\end{tabular}
\end{center}
The final column lists the physical rays $Aq$.
All entries are obtained from
\eqref{eq:x6-matrix-mutation}, \eqref{eq:x6-clip} and
\eqref{eq:x6-linear-update} with the two displayed input tables;
Appendix~\ref{app:x6-certificate} carries out exactly this recurrence.
The possible rays in every sector are contained in
$\{D_0,K_1,K_2\}$, proving the lemma.
\end{proof}

\subsection{Simultaneous limits and completion of the proof}

\begin{lemma}\label{lem:x6-limits}
The cone $\operatorname{cone}(D_0,K_1,K_2)$ is contained in $Z$.
\end{lemma}

\begin{proof}
The center mutation has index
$-\mathbf e_t+\mathbf e_{a_1}+\mathbf e_{a_2}+\mathbf e_s$:
these are the three outgoing approximation summands at $t$.
Adding $\mathbf e_{b_1}+\mathbf e_{b_2}$, whose
objects remain in that same adjacent cluster, gives
\[
 g_0=(1,1,1,1,1,-1)\in\mathscr F.
\]
The return word $F$ satisfies, for every integer $m\geq0$,
\begin{equation}\label{eq:x6-F-drift}
 F(g_0+3mD_0)=g_0+3(m+1)D_0.
\end{equation}
To check every sign, the successive pivot coordinates along the ten
mutations of $F$, starting at $g_0+3mD_0$, are
\begin{align*}
 &1+6m,\quad 1,\quad 3m,\quad 3+3m,\quad 1+3m,\\
 &2+3m,\quad 2+3m,\quad -1,\quad 3+3m,\quad 4+3m.
\end{align*}
They have the indicated fixed signs for $m\geq0$; the zero at
$m=0$ is allowed in either branch. Applying
\eqref{eq:x6-tropical} with these signs and the stated readout gives
$(1,1,1,1,7+6m,-4-3m)$, proving
\eqref{eq:x6-F-drift}. Since $F$ preserves the rooted fan,
\[
 F^m(g_0)=g_0+3mD_0\in\mathscr F.
\]

For either pair, its first two $\alpha_i$ steps give
$(1,1)\mapsto(1,-1)\mapsto(-1,-1)$ and add $2$ to the center.
Each further step adds $2K_i$, with no change to the center or the
leaf. Therefore, executing $F^m$ first, then $n_1$ copies of
$\alpha_1$, then $n_2$ copies of $\alpha_2$, gives
\begin{equation}\label{eq:x6-joint-drift}
 \begin{split}
 g_{m,n_1,n_2}={}&(-1,-1,-1,-1,1,3)+3mD_0\\
 &{}+2(n_1-2)K_1+2(n_2-2)K_2\in\mathscr F
 \end{split}
\end{equation}
for $m\geq0$ and $n_1,n_2\geq2$.

To obtain every nonnegative combination at once, fix $a,b,c\geq0$
and choose
\[
 m_N=\lfloor Na/3\rfloor,\qquad
 n_{1,N}=2+\lfloor Nb/2\rfloor,\qquad
 n_{2,N}=2+\lfloor Nc/2\rfloor.
\]
The fan support is invariant under positive scaling, and
\eqref{eq:x6-joint-drift} gives
\[
 N^{-1}g_{m_N,n_{1,N},n_{2,N}}
       \longrightarrow aD_0+bK_1+cK_2.
\]
This proves the full cone assertion, including zero coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:x6-density}]
If $Z$ were a proper subset of $\R^6$, the integral minimum and
normalization above would give $g\notin Z$ in one of the five
sectors. Minimality of its positive leaf coordinate implies
$r_v(g)\geq r$ for each of the six return comparisons. By
Lemma~\ref{lem:x6-finite}, $g$ belongs to
$\operatorname{cone}(D_0,K_1,K_2)$; by
Lemma~\ref{lem:x6-limits}, it belongs to $Z$, a contradiction.
Thus the rooted fan for $B_0$ is dense. A mutation sequence and
its integral piecewise-linear coordinate homeomorphism transport
this density to every matrix in its mutation class.
\end{proof}

\section{The separator model}\label{sec:separator}

We now specify the PBW parameters in Theorem~\ref{thm:pbw-main}.
All vector spaces and representation varieties in this and the next
section are over $\C$. Put
\[
 \mathbf j=c^{\ell+1}=(j_1,\ldots,j_N),\qquad N=|D|(\ell+1),
\]
where $c$ is the decreasing-height Coxeter word fixed in
Section~\ref{sec:setup}. If $k$ is the $(r(k)+1)$st occurrence of $j_k$,
write a simple module uniquely as
\begin{equation}\label{eq:separator-target}
 S(w)=L\left(\prod_{k=1}^{N}
       Y_{j_k,\varepsilon^{\xi_{j_k}-2r(k)}}^{w_k}\right),
 \qquad w\in\N^N.
\end{equation}
For positions in a word, $k^-$ and $k^+$ denote the previous and next
positions of the same color; a missing predecessor is $0$ and a missing
successor is $+\infty$. Set $\mathbf e_0=0$. The full initial degree of the
simple class in \eqref{eq:separator-target} is
\begin{equation}\label{eq:old-pbw-degree}
 Uw,\qquad U\mathbf e_k=\mathbf e_k-\mathbf e_{k^-}.
\end{equation}
Indeed the initial variable at $k$ has highest monomial equal to the
product of the fundamental monomials at all occurrences of $j_k$ up to
$k$, by \eqref{eq:kr-seed}. Inverting this cumulative change of
coordinates gives \eqref{eq:old-pbw-degree}, including its frozen rows.
This is also the degree formula in
\cite[Theorem~7.10]{Qin25a}.

\subsection{A reduced word and its hereditary quiver}

Adjoin colors $h_1,\ldots,h_{N-1}$ to the original Cartan matrix.
Keep its old entries, give every new diagonal entry the value $2$, and
put $-2$ between a separator and every other distinct color, including
the other separators. This defines a symmetric generalized Cartan
matrix, denoted by $\mathsf C$. Consider the word
\begin{equation}\label{eq:separator-word}
 \mathbf i
 =(j_1,h_1,j_2,h_2,\ldots,h_{N-1},j_N),
 \qquad R=2N-1.
\end{equation}
It is reduced. In fact, each separator has infinite Coxeter exponent
with every other color. The enlarged Coxeter group is the free product
of the original Coxeter group and the order-two groups generated by the
separators. The displayed expression is in reduced free-product normal
form, with each old factor a single simple reflection. Its Coxeter
length is therefore $R$.

Choose an acyclic orientation $Q$ of the enlarged graph. Its double
$\overline Q$ adds an arrow $a^*$ opposite to each arrow $a$ of $Q$.
The preprojective algebra is
\[
 \Pi=\C\overline Q\Big/
 \left\langle\sum_{a\in Q_1}(aa^*-a^*a)\right\rangle,
\]
where $Q_1$ is the arrow set. We use finite-dimensional nilpotent
left modules: all sufficiently long paths act by zero.
A module $X$ is rigid if $\Ext^1_\Pi(X,X)=0$, and a brick if
$\End_\Pi(X)=\C$. Use the GLS Frobenius category
$\cC_{\widetilde w}$ and its reduced-word cluster-tilting object
$V=\bigoplus_{p=1}^{R}V_p$. Positions are numbered in the order of
\eqref{eq:separator-word}; in the reversed display of a reduced word
used in \cite{GLS11}, writing $i_p$ for the $p$th letter gives
$\widetilde w=s_{i_R}\cdots s_{i_1}$.
Explicitly, let $\widehat I_i$ be the injective envelope of the
vertex simple $S_i$. For a list $(j_1,\ldots,j_t)$, form
$0=X_0\subseteq X_1\subseteq\cdots\subseteq X_t\subseteq X$
by requiring that $X_r/X_{r-1}$ is the maximal direct sum of copies
of $S_{j_r}$ in the socle of $X/X_{r-1}$, and set
$\operatorname{soc}_{(j_1,\ldots,j_t)}X=X_t$. Then
\[
 V_p=\operatorname{soc}_{(i_p,\ldots,i_1)}\widehat I_{i_p},
 \qquad \cC_{\widetilde w}=\operatorname{Fac}(V),
\]
where $\operatorname{Fac}(V)$ consists of quotients of finite direct
sums of $V$ \cite[Section~2.4]{GLS11}. In particular the successive
socles in $V_p$ are taken in the order $i_p,i_{p-1},\ldots,i_1$.
The layer modules are defined by
the canonical exact sequences
\begin{equation}\label{eq:gls-layer-sequences}
 0\longrightarrow V_{p^-}\xrightarrow{I_p}V_p
   \longrightarrow B_p\longrightarrow0,\qquad V_0=0.
\end{equation}
Each $B_p$ is a rigid brick. Every object of $\cC_{\widetilde w}$ has
a filtration whose successive quotients are $B_p^{a_p}$, in increasing
order of $p$, with uniquely determined multiplicities
\cite[Lemma~9.8, Corollary~9.9 and Lemmas~10.1--10.2]{GLS11}.

Define an acyclic quiver $K$ on $\{1,\ldots,R\}$ by taking a basis of
the entire vector space $\Ext^1_\Pi(B_q,B_p)$ as arrows $q\to p$,
for every $p<q$. Define
\begin{equation}\label{eq:separator-vector}
 \mathbf a=(w_1,0,w_2,0,\ldots,0,w_N)\in\N^R.
\end{equation}
These data give the \emph{separator model} used in the theorem.
Its prehomogeneity condition means that the affine variety
\[
 \rep(K,\mathbf a)
 =\bigoplus_{q\to p}\Hom_\C(\C^{a_q},\C^{a_p})
\]
has a Zariski open orbit under $\prod_p\GL_{a_p}(\C)$, acting on an
arrow $\alpha:q\to p$ by $y_\alpha\mapsto g_p y_\alpha g_q^{-1}$.
Since this variety is
irreducible, such an orbit is dense. The choices of bases of the Ext
spaces do not affect the condition.

\subsection{The original ice matrix and auxiliary normalization}

We use the positive-word convention of
\cite[Lemma~6.3]{Qin25a}. For a word $\mathbf i$, its exchange matrix
has all positions as rows and the nonlast positions as columns. Its
entries are
\begin{equation}\label{eq:word-ice-matrix}
 b_{pk}=\begin{cases}
  1,&p=k^-,\\
 -1,&p=k^+,\\
 \mathsf C_{i_p,i_k},&p<k<p^+<k^+,\\
 -\mathsf C_{i_p,i_k},&k<p<k^+<p^+,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The same convention is used by GLS: their endomorphism quiver has
horizontal arrows $k^+\to k$ and their matrix entry is the number of
arrows $k\to p$ minus the number of arrows $p\to k$
\cite[Section~9.4]{GLS13}. This fixes the sign in both the degree
calculations and the cluster-character formula below.

Let $\mathscr A_v^+$ be the integral enlarged quantum unipotent algebra
over $\Z[v^{\pm1}]$ with this reduced-word seed. Its frozen variables are the last occurrences
of all colors. In particular, each separator variable $H_p$, at
position $2p$, is frozen, while the old mutable and frozen positions
are exactly those of $\mathbf j$. Inserting separators preserves every
successor relation and every interlacing inequality between old
positions in \eqref{eq:word-ice-matrix}. Consequently, after placing
the old rows first, its extended matrix has the form
\begin{equation}\label{eq:separator-block}
 \widehat B=\begin{pmatrix}B\\ C\end{pmatrix},
\end{equation}
where $B$ is the entire original ice matrix, including the original
frozen rows.

Project the root-lattice grading of $\mathscr A_v^+$ to the coordinates
of the separator simple roots. Write $O$ for the matrix of the degrees
of its old initial variables and $E$ for the matrix of the degrees of
$H_1,\ldots,H_{N-1}$. The weight of $H_p$ is
\[
 s_{i_1}\cdots s_{i_{2p-1}}\alpha_{h_p}.
\]
Reflections at colors preceding $h_p$ can change only the coordinates
of those colors. Thus its $h_p$ coefficient is $1$ and its later
separator coefficients vanish. The matrix $E$ is upper triangular
with diagonal $1$, hence is unimodular. Localize only these variables:
\begin{equation}\label{eq:separator-zero-ring}
 \mathscr L=\mathscr A_v^+[H_1^{-1},\ldots,H_{N-1}^{-1}],
 \qquad D_v^+=\mathscr L_0.
\end{equation}
Every homogeneous element has a unique integral power of the $H_p$
which brings its auxiliary degree to zero. Products are normalized to
have leading coefficient $1$ in the torus.

Put
\begin{equation}\label{eq:separator-embedding}
 \eta=-E^{-1}O,\qquad
 \iota=\begin{pmatrix}I_N\\ \eta\end{pmatrix},\qquad
 M_D(g)=\widehat M(\iota g).
\end{equation}
Here $\widehat M$ is the normalized enlarged toric frame. Homogeneity
of the exchange relations gives $OB+EC=0$, so that
\begin{equation}\label{eq:separator-columns}
 C=\eta B,\qquad \widehat B=\iota B.
\end{equation}
Use the common quantum normalization with compatibility multiplier
$2$ \cite[Lemma~7.3.2]{Qin17}\cite[Proposition~10.1]{GLS13}.
If $\widehat\Lambda$ is the enlarged compatible form, then
\[
 \Lambda_D=\iota^t\widehat\Lambda\iota,
 \qquad \Lambda_DB=-2J_M,
\]
where $J_M$ inserts the mutable coordinates into all old coordinates.
Thus \eqref{eq:separator-embedding} is a quantum seed with the original
full ice matrix.

\begin{lemma}\label{lem:separator-mutation}
Every finite sequence of mutable labels of the enlarged seed induces
the same sequence of mutations of the normalized old seed. Moreover,
$D_v^+$ is precisely the algebra generated by these normalized cluster
variables and the noninverted original frozen variables.
\end{lemma}
\begin{proof}
At any current seed use the notation $\eta$, $B$ for its normalization
matrix and old exchange matrix. For a mutation at $k$, set
$b=B\mathbf e_k$, $c=\eta b$, and let $n_j$ be column $j$ of $\eta$. The
normalizing auxiliary exponent of the new variable is
\begin{equation}\label{eq:separator-mutating-degree}
 n'_k=-n_k+\eta[b]_+-[c]_+.
\end{equation}
The enlarged exchange terms have exponent vectors
\[
 (-\mathbf e_k+[b]_+,[c]_+),\qquad
 (-\mathbf e_k+[-b]_+,[-c]_+).
\]
Adding $(0,n'_k)$ changes them respectively into
$\iota(-\mathbf e_k+[b]_+)$ and
$\iota(-\mathbf e_k+[-b]_+)$.
For the second identity use $c=[c]_+-[-c]_+=\eta b$.
The quantum scalar caused by multiplication by the normalizing
auxiliary monomial is the same for both terms: their difference is
$\widehat B\mathbf e_k$, and every frozen vector pairs to zero with that
column. After leading-coefficient normalization we obtain exactly the
quantum exchange relation for $(B,\Lambda_D)$.

Matrix mutation restricted to the old rows is the usual mutation of
$B$. The grading remains homogeneous, and \eqref{eq:separator-columns}
is reestablished with the new $\eta$. This proves the first statement
by induction on the length of the sequence, starting with the actual
old variables at the initial seed.

The enlarged unipotent algebra is generated by its ordinary quantum
cluster variables and its polynomial frozen variables
\cite[Theorem~12.3]{GLS13}\cite[Theorem~8.10(3)]{Qin25a}.
An element of $\mathscr L$ is therefore a finite linear combination
of products of these generators and auxiliary frozen inverses. All
factors are homogeneous. Project an expression for an element of
$\mathscr L_0$ to degree zero, keeping only its homogeneous products of
degree zero. Replace every old cluster-variable factor by its
normalization. An auxiliary monomial remains, with degree zero; its
exponent is zero because $E$ is invertible. The result is a product of
normalized old cluster variables, in which every original frozen
exponent is nonnegative. Conversely, these generators belong to
$\mathscr L_0$. This proves the assertion about the whole algebra
$D_v^+$.
\end{proof}

\subsection{The basis comparison}

\begin{proposition}\label{prop:separator-based}
At $v=1$, auxiliary normalization gives a based ring isomorphism
\[
 D_v^+\big|_{v=1}\ \simeq\ K_0(\cC_\ell^{\leq\xi})
\]
which fixes the original KR initial variables. If $b(\mathbf a)$ is
the upper global basis element with PBW vector
\eqref{eq:separator-vector}, its auxiliary normalization maps to
$[S(w)]$.
\end{proposition}
\begin{proof}
First invert the original frozen variables as well, and denote the
resulting degree-zero algebra by $D_v^\times$. The enlarged upper
global basis after frozen localization is its common triangular basis
\cite{Qin17,Qin25a}. Its elements are homogeneous, normalized frozen
multiplication permutes them, and their full leading degrees run
bijectively through $\Z^R$. A homogeneous pointed element has the
degree of its leading monomial. Its auxiliary degree is zero exactly
when its leading exponent belongs to
\[
 \ker(O\ E)=\{(g,\eta g):g\in\Z^N\}=\iota\Z^N.
\]
The degree-zero basis therefore has one element for every full old
degree $g\in\Z^N$.

Dominance orders agree under this correspondence, because
$\widehat B=\iota B$ and $\iota$ is injective. Normalizing a triangular
multiplication relation by an auxiliary monomial preserves its
coefficients: the scalar is common to all its terms, since their
exponent differences lie in the image of $\widehat B$. Bar invariance,
the triangular coefficient condition, and cluster-monomial containment
are consequently preserved. Lemma~\ref{lem:separator-mutation} makes
this true at every seed. Thus the resulting basis, denoted
$\mathscr B_D^\times$, is the common triangular basis of $D_v^\times$.
This is the degree-zero instance of the basis-transport argument in
\cite[Lemma~4.17 and Proposition~4.18]{Qin25a}; here both the complete
degree set and its dominance order have been checked explicitly.

Before inverting the old frozen variables, localizing the upper basis
only at the $H_p$ gives a homogeneous basis of $\mathscr L$. Its
degree-zero part is a basis $\mathscr B_D^+$ of $D_v^+$ and is a subset
of $\mathscr B_D^\times$. Linear independence then proves
\begin{equation}\label{eq:separator-basis-intersection}
 \mathscr B_D^+=\mathscr B_D^\times\cap D_v^+.
\end{equation}
Let $\Lambda_H$ be the actual HL form, with the same matrix $B$ and
compatibility multiplier $2$.
Write $\mathscr B_H^\times$ for its localized common triangular
simple basis and $\mathscr B_H^+$ for the subset of actual simple
classes in the original nonlocalized ring.
Set $\Omega=\Lambda_D-\Lambda_H$.
Then $\Omega B=0$ and $B^t\Omega=0$, so $\Omega$ descends to the
quotient group $G=\Z^N/\operatorname{im}B$. Define the linear torus
map $\mathcal T$ by $M_D(g)\mapsto M_H(g)$ and $v\mapsto v$.
Here $M_H$ is the normalized toric frame of the original quantum
affine seed. Write $*_D,*_H$ for the two quantum products and
$\deg_G M(g)$ for the image of $g$ in $G$.
For $G$-homogeneous elements $f,h$ it satisfies
\begin{equation}\label{eq:separator-twist}
 \mathcal T(f*_Dh)
  =v^{\Omega(\deg_G f,\deg_G h)}
     \mathcal T(f)*_H\mathcal T(h).
\end{equation}
The exponent is independent of its representatives. If $f,h$ are
pointed at $g,g'$, divide their product by its leading scalar
$v^{\Lambda_D(g,g')}$; \eqref{eq:separator-twist} becomes the product
normalized by $v^{\Lambda_H(g,g')}$ on the right. Hence normalized
products, exchange relations, and triangular multiplication
coefficients are unchanged. All cluster variables and pointed basis
elements are $G$-homogeneous. Induction on mutations shows that
$\mathcal T$ maps each cluster variable to the variable at the same
label and the same mutation word for $\Lambda_H$.

The map preserves all full leading degrees, bar invariance and
dominance orders. Uniqueness of the common triangular basis, or
\cite[Lemma~4.17]{Qin25a}, therefore gives
$\mathcal T(\mathscr B_D^\times)=\mathscr B_H^\times$.
Equation~\eqref{eq:separator-twist} also shows that it maps the
ordinary generated algebras onto one another: every product of
generators changes by a unit power of $v$, and the inverse map has
the same property. Intersecting with those algebras in
\eqref{eq:separator-basis-intersection} gives
\[
 \mathcal T(\mathscr B_D^+)=\mathscr B_H^+.
\]
By \cite[Section~7.6 and Theorem~7.10]{Qin25a}, the basis on the right
is the actual simple basis in the original window. At $v=1$ the scalar
in \eqref{eq:separator-twist} is $1$, so this linear correspondence is
a ring isomorphism. To see independence after specialization,
consider a finite putative relation and choose a leading label $g$
which belongs to none of the sets $g'+B\N^M$ for the other labels
$g'$ in that relation. Such a label exists because injectivity of
$B$ makes the order $g'\leq g$ defined by $g-g'\in B\N^M$
acyclic. The coefficient of $x^g$ in the relation is exactly the
coefficient of the basis element labeled by $g$, so it is zero.
Repeating this argument removes every term. This proves the asserted
based classical identification.

Finally put
$\widetilde U\mathbf e_p=\mathbf e_p-\mathbf e_{p^-}$
for the enlarged word.
The upper basis element $b(\mathbf a)$ is pointed at
\begin{equation}\label{eq:enlarged-pbw-degree}
 \widetilde U\mathbf a.
\end{equation}
Indeed the dual PBW generator for $B_p$ is the fundamental word
variable, whose degree is $\mathbf e_p-\mathbf e_{p^-}$
\cite[Corollary~12.4]{GLS13}\cite[Lemma~8.4 and Theorem~8.10]{Qin25a}.
The standard monomials have these additive leading degrees, and the
upper basis has the same labels. Normalizing $b(\mathbf a)$ changes
only separator coordinates. Its old coordinates remain $Uw$, so its
image is exactly the simple in \eqref{eq:separator-target}, by
\eqref{eq:old-pbw-degree} and uniqueness of the full degree label.
\end{proof}

At separator position $2p$, $(2p)^-=0$ and $B_{2p}=V_{2p}$ is
projective-injective in the full GLS category. Its vertex is isolated
in $K$. Its zero entry in \eqref{eq:separator-vector} contributes
a point to the representation variety.
When $N=1$, there are no separators, all matrices involving auxiliary
coordinates are empty, and the normalization is the identity.

\section{Prehomogeneous PBW parameters}\label{sec:pbw}

We prove the hereditary statement needed for the separator model.
The arguments in the next three subsections work for any fixed reduced
word of a symmetric Cartan matrix. We keep its actual GLS category,
root $V$, layer sequences \eqref{eq:gls-layer-sequences}, and the full
Ext-quiver $K$; its length is denoted by $R$.
In these subsections $M=\{p:p^+<\infty\}$ is the set of its
nonlast positions and $\widehat B$ is its full ice matrix.

\subsection{An exact realization of the whole stratum}

Let $\mathscr S_{\mathbf a}$ denote the GLS stratum of modules with
layer multiplicities $\mathbf a$. We need to realize every isomorphism
class in this stratum, including classes outside its generic orbit.

\begin{lemma}\label{lem:full-ext-quotient}
For $p<q$ there is an identification
\begin{equation}\label{eq:full-ext-quotient}
 \Ext^1_\Pi(B_q,B_p)=
 \frac{\Hom_\Pi(V_{q^-},V_p)}
 {I_p\Hom_\Pi(V_{q^-},V_{p^-})+
       \Hom_\Pi(V_q,V_p)I_q}.
\end{equation}
\end{lemma}
\begin{proof}
The module $V_q$ is projective-injective in the prefix category
associated with $(i_q,\ldots,i_1)$; this extension-closed category
contains $B_p$. Consequently $\Ext^1_\Pi(V_q,B_p)=0$.
Apply $\Hom_\Pi(-,B_p)$ to the layer sequence at $q$. Its connecting
map identifies $\Ext^1_\Pi(B_q,B_p)$ with the cokernel of
\[
 \Hom_\Pi(V_q,B_p)\longrightarrow\Hom_\Pi(V_{q^-},B_p).
\]
Every map in these two spaces lifts to $V_p$, because all the $V_s$
are mutually rigid, in particular
$\Ext^1(V_q,V_{p^-})=\Ext^1(V_{q^-},V_{p^-})=0$.
The ambiguity in a lift to $V_p$ is a map through $I_p$; the ambiguity
in the cokernel is a map extending across $I_q$. These are precisely
the two denominator terms in \eqref{eq:full-ext-quotient}.
\end{proof}

For each $p<q$, choose a linear section $\sigma_{pq}$ of the quotient
in \eqref{eq:full-ext-quotient}, and a basis $\epsilon_{pq,\alpha}$ of
that entire Ext space. If $y$ is a representation of $K$, with vertex
spaces $Y_q$ and arrow maps $y_{pq,\alpha}:Y_q\to Y_p$, define
\begin{equation}\label{eq:hereditary-presentation}
 D(y):\bigoplus_q V_{q^-}\otimes Y_q
       \longrightarrow\bigoplus_q V_q\otimes Y_q
\end{equation}
by the blocks
\[
 D(y)_{qq}=I_q\otimes1,
 \qquad
 D(y)_{pq}=\sum_\alpha\sigma_{pq}(\epsilon_{pq,\alpha})
                           \otimes y_{pq,\alpha}\quad(p<q),
 \qquad D(y)_{pq}=0\quad(p>q).
\]
Set $F(y)=\coker D(y)$. Write $\rep K$ for the category of
finite-dimensional representations of $K$.

\begin{proposition}\label{prop:whole-stratum-functor}
The construction $F$ is an additive exact functor
$\rep K\to\cC_{\widetilde w}$ with $F(E_q)=B_q$, where $E_q$ has
space $\C$ at vertex $q$, zero at the other vertices, and zero
arrow maps. At any dimension vector $\mathbf a$, its values cover
every isomorphism class in $\mathscr S_{\mathbf a}$. It can be realized
as a polynomial family of $\Pi$-module matrices on one fixed vector
space.
\end{proposition}
\begin{proof}
The map $D(y)$ is injective: if a vector is in its kernel, its last
nonzero block would lie in the kernel of the corresponding injective
diagonal block $I_q\otimes1$. Descending induction eliminates every
block. Intersecting its image with the first $s$ target blocks gives
exactly the image of the first $s$ source blocks, by the same argument
on the later blocks. The images of the first $s$ target blocks in its
cokernel therefore provide a filtration with quotients
$B_s\otimes Y_s$. This puts $F(y)$ in the stated stratum and in the
extension-closed category $\cC_{\widetilde w}$.

A morphism of $K$-representations consists of vertex maps intertwining
all arrow maps. Tensoring these vertex maps with the identity on the
$V_q$ and $V_{q^-}$ produces a commuting diagram of the presentations
\eqref{eq:hereditary-presentation}. Passing to cokernels defines $F$
on morphisms, respects composition, and is additive. A short exact
sequence of representations is exact at each vertex. The corresponding
two sequences of source and target sums are exact, and all three
presentation maps are injective. The snake lemma gives a short exact
sequence of their cokernels. This proves exactness.

For surjectivity on isomorphism classes, take an object $X$ with the
specified filtration and construct its presentation inductively. Suppose
the preceding filtered object $X_{q-1}$ has an upper triangular
presentation with diagonal blocks $I_p^{a_p}$ for $p<q$. In an
extension
\[
 0\longrightarrow X_{q-1}\longrightarrow X_q
       \longrightarrow B_q^{a_q}\longrightarrow0,
\]
the map $V_q^{a_q}\to B_q^{a_q}$ lifts to $X_q$. Indeed $V_q$ is
projective in the prefix category containing the extension. The
restriction of this lift to $V_{q^-}^{a_q}$ lands in $X_{q-1}$. It
lifts through the target of the preceding presentation, because that
presentation has kernel $\bigoplus_{p<q}V_{p^-}^{a_p}$, which has
vanishing $\Ext^1$ from $V_{q^-}$. These lifts produce an upper
triangular presentation of $X_q$ with the required diagonal. This is
also the block construction underlying
\cite[Proposition~10.5]{GLS11}.

It remains to reduce its upper blocks to the chosen sections. Process
the block $(p,q)$ in increasing order of $q-p$. Modulo the section,
the unwanted part of this block has the form
\[
 (I_p\otimes1)A+C(I_q\otimes1)
\]
by \eqref{eq:full-ext-quotient}, tensored with
$\Hom_\C(\C^{a_q},\C^{a_p})$. Subtracting the appropriate multiple of
source block $p$ from source block $q$ removes the first term.
Subtracting the appropriate multiple of target block $q$ from target
block $p$ removes the second. These are actual invertible unit upper
triangular module automorphisms. The first operation can additionally
change only blocks $(r,q)$ with $r<p$; the second can additionally
change only blocks $(p,s)$ with $s>q$. Those blocks have larger
distance. Thus neither the diagonal nor any already treated block
changes. After finitely many operations every block belongs to its
chosen section, giving precisely $D(y)$ for some representation $y$.
Its cokernel is still $X$.

To check polynomial dependence, choose at each vertex of $Q$ fixed
vector-space complements $W_q$ to $I_q(V_{q^-})$ in $V_q$. Every
coset modulo the image of $D(y)$ has a unique representative in
$\bigoplus_q W_q\otimes\C^{a_q}$. Find it by eliminating the image
part of the last block, then the preceding blocks in descending order.
Only the fixed inverses of $I_q$ on their images are used. All other
operations are sums and products of the off-diagonal blocks, hence are
polynomial in the arrow matrices of $y$. Apply this reduction after
each $\Pi$-arrow map on the target sum. The induced arrow matrices on
the fixed complement space are polynomial and represent $F(y)$.
\end{proof}

\subsection{Open orbits give actual rigidity}

\begin{proposition}\label{prop:hereditary-rigidity-transfer}
If $y$ is a rigid representation of $K$, then $F(y)$ is rigid as an
actual $\Pi$-module. In particular this holds for rigid direct sums,
and transfers both cross-$\Ext^1$ vanishings of every compatible pair.
\end{proposition}
\begin{proof}
Let $Y_q$ be the space of $y$ at vertex $q$.
The length-one projective resolution for an acyclic quiver gives
the exact sequence
\[
\begin{split}
0\longrightarrow\End_K(y)\longrightarrow
 \bigoplus_q\End_\C(Y_q)\xrightarrow{\partial_y}
 \bigoplus_{\alpha:q\to p}\Hom_\C(Y_q,Y_p)
 \longrightarrow\Ext^1_K(y,y)\longrightarrow0,\\
 \partial_y((f_q)_q)_\alpha=f_p y_\alpha-y_\alpha f_q.
\end{split}
\]
The middle map is the derivative of vertex base change.
Its kernel is the stabilizer's Lie algebra, so its image has the
dimension of the orbit. Taking dimensions gives
\[
 \dim\rep(K,\mathbf a)
 -\dim\bigl((\textstyle\prod_q\GL_{a_q})\cdot y\bigr)
 =\dim\Ext^1_K(y,y).
\]
If $y$ is rigid, its orbit is open dense in the irreducible affine
space $\rep(K,\mathbf a)$; conversely an open orbit is rigid.

Put $X=F(y)$ and $d=\sum_q a_q\dim B_q$, a dimension vector on $Q$.
The polynomial family in Proposition~\ref{prop:whole-stratum-functor}
gives a morphism
\[
 \GL_d\times\rep(K,\mathbf a)\longrightarrow\mathscr S_{\mathbf a}
\]
which is surjective, since every isomorphism class occurs. Here
$\GL_d$ is the product of general linear groups at the vertices of
$Q$. Base changes of $y$ induce actual isomorphisms of the
presentations, so the image of $\GL_d$ times its open orbit is the
single orbit $\GL_d\cdot X$. This orbit is dense in the closure of
$\mathscr S_{\mathbf a}$.

By \cite[Proposition~14.6]{GLS11}, this closure is an irreducible
component of the nilpotent preprojective variety, of dimension
\[
 \dim\GL_d-\langle d,d\rangle_Q,
 \qquad
 \langle d,d\rangle_Q=\sum_i d_i^2-\sum_{i\to j\text{ in }Q}d_id_j.
\]
The orbit dimension is $\dim\GL_d-\dim\End_\Pi(X)$. Density therefore
gives $\dim\End_\Pi(X)=\langle d,d\rangle_Q$. The preprojective
Euler identity \cite[Lemma~2.1]{GLS11} now yields
\[
 \dim\Ext^1_\Pi(X,X)
 =2\dim\End_\Pi(X)-2\langle d,d\rangle_Q=0.
\]
Apply the same argument to a rigid sum $y\oplus z$. Since $F$ is
additive, the four summands of $\Ext^1(F(y)\oplus F(z),F(y)\oplus F(z))$
all vanish. This proves the cross-extension assertion.
\end{proof}

\subsection{Finite paths from the prescribed GLS root}

In this subsection an object is called reachable if all its
indecomposable summands occur together in a cluster-tilting object
obtained from $V$ by finitely many mutations. Multiplicities are
allowed. Work first in the stable $2$-Calabi--Yau category
$\underline{\cC}_{\widetilde w}$. Restoring its fixed
projective-injective summands lifts every path to the Frobenius
category, with its frozen variables unchanged.
The stable category has the same objects and quotients morphisms
by those factoring through projective-injective objects.
Its suspension $[1]$ is the cosyzygy: a sequence
$0\to X\to I\to X[1]\to0$ with $I$ projective-injective defines it.

For each color $i$, write its positions as
$p_{i,1}<\cdots<p_{i,t_i}$.
Process the positions $k=1,\ldots,R$ in order. At
$k=p_{i,a}$ append the mutation labels
\[
 p_{i,1},p_{i,2},\ldots,p_{i,t_i-a};
\]
the block is empty for $a=t_i$. The resulting word has length
$\sum_i t_i(t_i-1)/2$.
The generalized determinantal exchange identities
\cite[Section~13, Theorem~13.1]{GLS11} show that, just before the
block for $p_{i,a}$, the first $i$-label carries
$V_{p_{i,a}}/V_{p_{i,a-1}}=B_{p_{i,a}}$, with
$V_{p_{i,0}}=0$. The word ends at
$I_{\widetilde w}\oplus\Omega^{-1}_{\widetilde w}V$,
where $I_{\widetilde w}$ is the sum of the indecomposable
projective-injectives and $\Omega^{-1}_{\widetilde w}$ is cosyzygy
\cite[Sections~9.8 and~15.2]{GLS11}. Its stable image is $V[1]$.
Thus every layer is reachable.
Moreover the rooted component is invariant under both
shifts. Shift a known finite path $V\rightsquigarrow T$ and prepend
the fixed path $V\rightsquigarrow V[1]$ to obtain a path to $T[1]$.
Shifting the fixed path by $[-1]$ and reversing it gives a path
$V\rightsquigarrow V[-1]$, and the same reasoning gives negative
shift invariance.

We shall use the following precise form of reachable co-Bongartz
completion. If $T$ is cluster-tilting and a rigid $U$ is reachable
from $T$, choose a minimal left $\ad U$-approximation and complete it
to a triangle
\[
 T[-1]\longrightarrow U'\longrightarrow C\longrightarrow T.
\]
An approximation means that every map from $T[-1]$ to an object
of $\ad U$ factors through the displayed map $f:T[-1]\to U'$.
Minimality means that an endomorphism $h$ of $U'$ with $hf=f$
is invertible.
The basic object with additive hull $\ad(U\oplus C)$ is
cluster-tilting and reachable from $T$
\cite[Definition~2.5.1 and Theorem~4.2.3]{Cao21}. Finiteness is part of
the result: apply the completion to each seed on a finite path from
$T$ to a cluster containing $U$. Successive completed seeds are equal
or differ by one mutation; reverse this finite path of completed
seeds to reach the completion relative to $T$.

\begin{lemma}\label{lem:rooted-completions}
The following operations take place in the component of $V$.
\begin{enumerate}
\item If $A,B$ are reachable and $A\oplus B$ is rigid, then
$A\oplus B$ is reachable.
\item In a triangle
\begin{equation}\label{eq:rooted-cone}
 A\xrightarrow{f}B\longrightarrow D\longrightarrow A[1],
\end{equation}
if $A,B$ are reachable and $\Ext^1(D,B)=0$, then $D$ is reachable.
\item In \eqref{eq:rooted-cone}, if $B,D$ are reachable and
$\Ext^1(B,A)=0$, then $A$ is reachable.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), choose a reachable cluster-tilting object $T$ containing $A$.
The object $B$ is reachable from $T$, since both lie in the component
of $V$. Complete $B$ relative to $T$. For any indecomposable summand
$A_i$ of $A$,
\[
 \Hom(A_i[-1],B)=\Ext^1(A_i,B)=0.
\]
Its minimal left approximation is zero, whose cone is $A_i$.
The completion thus contains both $A$ and $B$. Repeating this
argument combines any finite compatible collection already known
individually to be reachable.

For (ii), apply $\Hom(-,B)$ to the triangle. The vanishing of
$\Ext^1(D,B)$ makes $\End(B)\to\Hom(A,B)$ surjective, so $f$ is a
left $\ad B$-approximation. Choose a reachable cluster-tilting object
containing the basic part of $A[1]$, using the shift invariance proved
above, and complete $B$ relative to it. Minimal left approximations
of each indecomposable summand of $A$ contribute their cones to this
completion. Their direct sums do the same for arbitrary
multiplicities. Every left approximation is, after a codomain
isomorphism, its minimal part together with a zero map into a redundant
summand of $\ad B$. Accordingly its cone is the minimal cone plus
that redundant summand. The entire $D$ therefore belongs to the
additive hull of the reachable completion. This argument also proves
its rigidity; in our applications rigidity is independently known
from Proposition~\ref{prop:hereditary-rigidity-transfer}.
For (iii), the opposite triangulated category has suspension
$[1]_{\rm op}=[-1]$ and triangle
\[
 D\longrightarrow B\longrightarrow A\longrightarrow D[1]_{\rm op}.
\]
Its required vanishing in (ii) is
$\Ext^1_{\rm op}(A,B)=\Ext^1(B,A)=0$.
Both starting objects $D,B$ are reachable, and the shift
invariance proved above applies in either category. Part (ii)
therefore gives reachability of $A$.
\end{proof}

\begin{proposition}\label{prop:hereditary-finite-reachability}
For every rigid representation $y$ of $K$, the actual module $F(y)$
is reachable from the GLS root $V$.
\end{proposition}
\begin{proof}
Call an indecomposable rigid representation exceptional.
Such a representation $E$ has $\End_K(E)=\C$.
To prove this, take a nonzero endomorphism $f$ and put
$J=\operatorname{im}f$, $K_0=\ker f$.
The extension $0\to K_0\to E\to J\to0$ lifts along $J\hookrightarrow E$
to an extension $0\to K_0\to Z\to E\to0$:
the obstruction belongs to $\Ext^2(E/J,K_0)=0$.
The middle term of the original extension is the pullback
$Z\times_E J$. If $i:E\to Z$, $p:E\to J$ and
$q:Z\to E$, $j:J\to E$ are the pullback maps, then
\[
 0\longrightarrow E
 \xrightarrow{(i,-p)}Z\oplus J
 \xrightarrow{(q,j)}E\longrightarrow0
\]
is exact. It splits by rigidity, so $Z\oplus J\simeq E\oplus E$.
Krull--Schmidt and $0<\dim J\leq\dim E$ give $J\simeq E$.
Hence $f$ is invertible. The finite-dimensional algebra $\End_K(E)$
is therefore a division algebra. Every endomorphism has an eigenvalue
$\lambda\in\C$; the noninvertible endomorphism $f-\lambda1$ must be
zero. This proves the assertion, the hereditary argument of
\cite[Lemma~4.1]{HR82}.

Induct on total dimension. At total dimension $1$
it is a vertex simple, whose image is a reachable layer $B_q$.
For a nonsimple exceptional representation $E$, Schofield induction
\cite[Theorem~3.1]{Ringel96} gives an exact sequence
\begin{equation}\label{eq:schofield-sequence}
 0\longrightarrow U^u\longrightarrow E\longrightarrow W^v
 \longrightarrow0,
 \qquad u,v>0,
\end{equation}
where $U,W$ are exceptional and
\[
 \Hom(U,W)=\Hom(W,U)=\Ext^1(U,W)=0.
\]
Both have strictly smaller total dimension than $E$. Their
extension-closed subcategory is the representation category of the
$r$-Kronecker quiver with sink $U$, source $W$, and
$r=\dim\Ext^1(W,U)$ arrows. This is an exact equivalence; all
extensions between its members are still computed in $\rep K$.

We spell out the finite rank-two construction, including its first
steps. If $r=0$ every representation is a sum of vertex simples.
For $r=1$, putting its single arrow matrix in rank normal form
decomposes the representation into vertex simples and copies of
the one-dimensional identity arrow. Hence the sole mixed
indecomposable is the middle term of
$0\to U\to E\to W\to0$. Suppose $r\geq2$. Put
$P_0=U$, $J_0=W$. The two chains start with
\begin{equation}\label{eq:kronecker-initial}
 \begin{aligned}
 0&\longrightarrow U^r\longrightarrow P_1
             \longrightarrow W\longrightarrow0,\\
 0&\longrightarrow U\longrightarrow J_1
             \longrightarrow W^r\longrightarrow0.
 \end{aligned}
\end{equation}
Here $(P_0,P_1)$ are the two indecomposable projectives and
$(J_0,J_1)$ the two indecomposable injectives. Subsequent terms fit in
the exact sequences
\begin{equation}\label{eq:kronecker-recursion}
 \begin{aligned}
 0&\longrightarrow P_{m-1}\longrightarrow P_m^r
                   \longrightarrow P_{m+1}\longrightarrow0,\\
 0&\longrightarrow J_{m+1}\longrightarrow J_m^r
                   \longrightarrow J_{m-1}\longrightarrow0
                   \qquad(m\geq1).
 \end{aligned}
\end{equation}
For completeness, these recursions can be obtained directly from
reflection functors. Source reflection replaces the source space by
the cokernel of its map to the direct sum of the $r$ sink spaces;
after interchanging the vertex names it takes $P_m$ to $P_{m+1}$.
For a representation with no source-simple summand, the combined
arrow map from the source to the direct sum of the sink spaces is
injective: its kernel is a sum of source simples, which split off
because that simple is injective. Dually, on the reflected side the
combined map onto the sink is surjective whenever the sink simple,
which is projective, is absent as a summand. The cokernel and kernel
constructions are inverse on these subcategories. The snake lemma
shows that they preserve short exact sequences. The injectivity and
surjectivity conditions are closed under extensions, so the same
equivalence preserves the ambient $\Ext^1$ spaces.
For the first recursion, set $A=\C^r$ with basis
$\mathbf e_1,\ldots,\mathbf e_r$. The projective $P_1$ has sink space
$A$, source space $\C$, and $j$th arrow $1\mapsto\mathbf e_j$.
Thus $P_1^r$ has sink $A\otimes A$, source $A$, and arrows
$v\mapsto\mathbf e_j\otimes v$. The representation $P_0$ embeds with
zero source and sink spanned by
$\sum_j\mathbf e_j\otimes\mathbf e_j$.
Its quotient has sink
$(A\otimes A)/\C(\sum_j\mathbf e_j\otimes\mathbf e_j)$, source $A$,
and the induced arrows. This is the source-reflection construction
of $P_2$, giving $0\to P_0\to P_1^r\to P_2\to0$.
Repeated source
reflection gives all the first sequences in
\eqref{eq:kronecker-recursion}; the dual kernel construction gives
the second sequences. It also proves that consecutive terms of each
chain are mutually $\Ext^1$-orthogonal, starting with the projective
or injective pair.

These chains exhaust the exceptional representations of the rank-two
category. If its sink and source dimensions are $s,t$, the
hereditary Euler formula and the Schur property just proved give
\[
 s^2+t^2-rst
 =\dim\End(E)-\dim\Ext^1(E,E)=1.
\]
When $s\geq t>0$, sink reflection followed by
interchanging vertices sends $(s,t)$ to $(t,rt-s)$, where
$0\leq rt-s<t$. The inequality follows by viewing the quadratic as
a polynomial in $s$: its value at $(r-1)t$ is $(2-r)t^2\leq0$,
while $s\geq t$ lies on the large-root branch. The identity
$s(s-rt)=1-t^2$ gives nonnegativity. The case $t\geq s$ is dual.
Thus repeated reflection reduces to a vertex simple in finitely many
steps, giving one of the displayed chains. At each step an
indecomposable other than the excluded simple remains in the reflection
equivalence. Reversing these equivalences from the final simple
identifies the representation up to isomorphism.

By induction $F(U)$ and $F(W)$ are reachable. Apply the exact
functor $F$ to \eqref{eq:kronecker-initial} and
\eqref{eq:kronecker-recursion}. Proposition~\ref{prop:hereditary-rigidity-transfer}
transfers the rigidity of each term and of every consecutive pair.
For the first preprojective term rotate the triangle to
\[
 F(W)[-1]\longrightarrow F(U)^r\longrightarrow F(P_1)
      \longrightarrow F(W).
\]
Its first two objects are reachable, and
$\Ext^1(F(P_1),F(U))=0$. Lemma~\ref{lem:rooted-completions}(ii)
therefore gives $F(P_1)$. For the first preinjective term use
\[
 F(J_1)\longrightarrow F(W)^r\longrightarrow F(U)[1]
      \longrightarrow F(J_1)[1]
\]
and $\Ext^1(F(W),F(J_1))=0$ from the rigid injective pair.
Part (iii) gives $F(J_1)$.
The same operations on
\eqref{eq:kronecker-recursion} successively give all $F(P_m)$ and
$F(J_m)$. For $r=1$ the first preprojective argument already gives
the sole mixed term. Every specified $E$ needs finitely many steps;
the outer induction terminates by the strict decrease of total
hereditary dimension in \eqref{eq:schofield-sequence}.

Finally a rigid representation is a finite direct sum of pairwise
$\Ext^1$-orthogonal exceptional representations, with possible
multiplicities. Their images are individually reachable by the
preceding argument and are mutually rigid by
Proposition~\ref{prop:hereditary-rigidity-transfer}.
Lemma~\ref{lem:rooted-completions}(i) places them in one reachable
cluster-tilting object. Restoring the projective-injective summands
gives the assertion in the actual Frobenius category.
\end{proof}

\subsection{Full degree labels and the return to the original window}

We compute the index in the full lattice, including the
projective-injective coordinates.

\begin{lemma}\label{lem:pbw-full-label}
If $y\in\rep(K,\mathbf a)$ is rigid, the cluster monomial of $F(y)$
is the specialization at $v=1$ of the upper basis element
$b(\mathbf a)$ for this reduced word.
\end{lemma}
\begin{proof}
Put $X=F(y)$. Its actual presentation is
\begin{equation}\label{eq:pbw-full-presentation}
 0\longrightarrow\bigoplus_qV_{q^-}^{a_q}
 \longrightarrow\bigoplus_qV_q^{a_q}
 \longrightarrow X\longrightarrow0.
\end{equation}
Applying $\Hom_\Pi(V,-)$ preserves exactness, since the source is in
$\ad V$ and $V$ is rigid. The resulting sequence is a projective
resolution of $\Hom_\Pi(V,X)$ over $\End_\Pi(V)^{\mathrm{op}}$.
Its full index is consequently
\begin{equation}\label{eq:pbw-full-index}
 g_V(X)=\sum_q a_q(\mathbf e_q-\mathbf e_{q^-})
          =\widetilde U\mathbf a
 \quad\text{in }\Z^R.
\end{equation}
Cancelling common projective summands in the presentation leaves
this difference unchanged. All frozen coordinates remain in
\eqref{eq:pbw-full-index}.

Here is the relation with the full GLS cluster-character formula.
Let $C_V=(\dim\Hom_\Pi(V_p,V_q))_{p,q}$ and let
$h=(\dim\Hom_\Pi(V_p,X))_p$. Exactness of the projective resolution
gives $h=C_Vg_V(X)$. The matrix $C_V$ is integrally invertible
in the GLS character formula. In the row-vector notation of
\cite[(1.3) and (6.7)--(6.9)]{GLS12}, the extended exponent is
$h^tC_V^{-t}=g_V(X)^t$. Thus it is exactly
\eqref{eq:pbw-full-index}, including the projective-injective rows.
The mutable columns of $C_V^{-t}$ are the exchange matrix with the
sign convention \eqref{eq:word-ice-matrix}. The full character formula
\cite[Theorem~4]{GLS12}, equivalently the Frobenius cluster character
of \cite[Sections~3--4]{FK10}, is therefore
\begin{equation}\label{eq:full-pbw-character}
 \varphi_X
 =x^{g_V(X)}
   \sum_{d\in\N^M}
     \chi\!\left(\operatorname{Gr}_d
                   \Ext^1_\Pi(V,X)\right)x^{\widehat B d}.
\end{equation}
Here $\chi$ is topological Euler characteristic.
Precomposition makes $\Ext^1_\Pi(V,X)$ a left
$\End_\Pi(V)^{\rm op}$-module. Maps through projective-injectives
act by zero, so the action factors through the stable endomorphism
algebra, whose vertex set is $M$.
The variety $\operatorname{Gr}_d$ parametrizes its submodules of
dimension vector $d$. The leading
monomial, however, uses every initial variable. The $d=0$ term has
coefficient $1$. Compatibility implies that $\widehat B$ has full
column rank, so no other term can have its exponent. Thus
\eqref{eq:full-pbw-character} is pointed at
$\widetilde U\mathbf a$ for the same dominance order as the upper
common triangular basis.

By Proposition~\ref{prop:hereditary-finite-reachability}, $X$ is
reachable, so $\varphi_X$ is an actual cluster monomial. Its quantum
lift belongs to the upper common triangular basis. Specializing a
pointed basis element preserves its leading term. A Laurent
polynomial cannot be pointed at two different degrees for this
order: each of those degrees would differ from the other by an
element of $\widehat B\N^M$, and injectivity forces both differences
to be zero. Its quantum lift therefore has degree
$\widetilde U\mathbf a$. On the other hand $b(\mathbf a)$ has that
same full degree by \eqref{eq:enlarged-pbw-degree}. Uniqueness of the
degree label in the upper basis proves
\[
 \varphi_X=b(\mathbf a)\big|_{v=1}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pbw-main}]
Use the precise separator word \eqref{eq:separator-word} and vector
\eqref{eq:separator-vector} of $S(w)$. Choose a representation $y$ in
the open orbit. The hereditary orbit formula shows that $y$ is rigid.
Propositions~\ref{prop:hereditary-rigidity-transfer} and
\ref{prop:hereditary-finite-reachability} produce an actual rigid
module $X=F(y)$ and a finite mutation path from the specified GLS
root to a cluster containing every indecomposable summand of $X$.
Lemma~\ref{lem:pbw-full-label} identifies its cluster monomial with
$b(\mathbf a)|_{v=1}$.

Every mutable label on this path is an old label, since all separators
are frozen. Lemma~\ref{lem:separator-mutation} transports exactly this
finite list of labels, one step at a time, to the normalized old
cluster algebra. Proposition~\ref{prop:separator-based} identifies its
initial variables with the prescribed KR variables
\eqref{eq:kr-seed}, and its normalized target with $[S(w)]$.
Thus the transported word starts at the required original seed.

To verify nonnegativity before concluding, write the enlarged
cluster monomial in its terminal seed as
\[
 \prod_{j\text{ old}}\widehat x_{j;t}^{m_j}
      \prod_{p=1}^{N-1}H_p^{c_p},
 \qquad m_j,c_p\in\N,
\]
at $v=1$. Normalize it to auxiliary degree zero, allowing inverses
of the $H_p$ only. Replace each old variable by its normalized
terminal variable. The remaining auxiliary factor has degree zero;
since $E$ is invertible, it is $1$. The resulting expression is
\[
 [S(w)]=\prod_{j\text{ old}}x_{j;t}^{m_j},\qquad m_j\in\N.
\]
These are the original terminal variables at the transported
seed. In particular the original frozen exponents are still the same
nonnegative integers $m_j$. This proves reachability in the ordinary
unlocalized ring. Monoidal categorification makes this simple real.

If $w=0$, the representation space at $\mathbf a=0$ is a point,
$F(0)=0$, and the conclusion is the empty cluster monomial $1$.
If $N=1$, the quiver $K$ has one vertex and no arrows; the conclusion
is the nonnegative power $x_1^{w_1}$, with the empty mutation word.
\end{proof}

Here \emph{nonfrozen}
means that it is not isomorphic to a module represented by one of
the original frozen variables.

\begin{corollary}\label{cor:pbw-prime}
A prime nonfrozen simple satisfying Theorem~\ref{thm:pbw-main} is a
cluster variable in the original Hernandez--Leclerc cluster structure.
\end{corollary}
\begin{proof}
The theorem writes its class as a nonnegative monomial in a reachable
seed. Monoidal categorification identifies this with the simple tensor
product of the corresponding factors. Two nontrivial factors, including
a repeated factor or a frozen factor accompanying a mutable one,
would contradict primeness. The sole factor is therefore a mutable
cluster variable, with exponent one.
\end{proof}

\appendix
\section{An exact certificate for the \texorpdfstring{$X_6$}{X6} comparison}
\label{app:x6-certificate}

The following Python~3.9 program implements
Lemma~\ref{lem:x6-finite} using the standard library.
The names \texttt{alpha1}, \texttt{alpha2}, \texttt{beta1},
\texttt{beta2}, \texttt{F} denote the corresponding return words;
\texttt{\_inv} denotes the inverse.
All matrices, readouts, sector maps, strict conditions and terminal
rays are included. The program checks every return matrix and every
terminal ray set, and prints the intermediate cell counts.

\begingroup
\fontsize{8}{9}\selectfont
\begin{verbatim}
"""Exact closed-cone certificate for the X6 finite-comparison lemma.

Python 3.9 or later; standard library only. All arithmetic is exact.
"""
from fractions import Fraction
from functools import lru_cache
from math import gcd

N = 6
I = tuple(tuple(int(i == j) for j in range(N)) for i in range(N))
B0 = (
    (0, 0, 2, 0, 0, -1),
    (0, 0, 0, 2, 0, -1),
    (-2, 0, 0, 0, 0, 1),
    (0, -2, 0, 0, 0, 1),
    (0, 0, 0, 0, 0, -1),
    (1, 1, -1, -1, 1, 0),
)
LOOPS = {
    "alpha1": ((0,), (2, 1, 0, 3, 4, 5)),
    "alpha1_inv": ((2,), (2, 1, 0, 3, 4, 5)),
    "alpha2": ((1,), (0, 3, 2, 1, 4, 5)),
    "alpha2_inv": ((3,), (0, 3, 2, 1, 4, 5)),
    "beta1": ((5, 2, 1, 0, 1), (3, 2, 4, 5, 0, 1)),
    "beta1_inv": ((5, 4, 5, 1, 3), (4, 5, 1, 0, 2, 3)),
    "beta2": ((5, 3, 0, 1, 0), (3, 2, 5, 4, 1, 0)),
    "beta2_inv": ((5, 4, 5, 0, 2), (5, 4, 1, 0, 3, 2)),
    "F": ((4, 2, 5, 0, 3, 1, 2, 0, 5, 3), (1, 5, 0, 2, 4, 3)),
    "F_inv": ((5, 1, 2, 3, 0, 5, 2, 1, 3, 4), (2, 0, 3, 5, 4, 1)),
}
WORDS = (
    ("alpha1", "beta1_inv"), ("alpha2", "beta1"),
    ("alpha2", "beta2_inv"), ("alpha1", "beta2"),
    ("alpha2_inv", "F"), ("alpha2_inv", "F_inv"),
)


def dot(a, b):
    return sum(x * y for x, y in zip(a, b))


def scale(k, a):
    return tuple(k * x for x in a)


def add(a, b, k=1):
    return tuple(x + k * y for x, y in zip(a, b))


def evaluate(A, x):
    return tuple(dot(row, x) for row in A)


def primitive(v):
    d = gcd(*v)
    assert d > 0
    return tuple(x // d for x in v)


def mutate(B, k):
    def entry(i, j):
        if i == k or j == k:
            return -B[i][j]
        x, y = B[i][k], B[k][j]
        return B[i][j] + max(x, 0) * max(y, 0) \
            - min(x, 0) * min(y, 0)
    return tuple(tuple(entry(i, j) for j in range(N)) for i in range(N))


@lru_cache(None)
def exact_rank(rows):
    pivots = {}
    for row in rows:
        r = list(map(Fraction, row))
        for j in range(len(r)):
            if r[j] == 0:
                continue
            if j not in pivots:
                d = r[j]
                pivots[j] = [x / d for x in r]
                break
            d = r[j]
            r = [x - d * y for x, y in zip(r, pivots[j])]
    return len(pivots)


def clip(cell, row, J):
    """Exact intersection with row >= 0, including all proper faces."""
    H, rays = cell
    if not any(row):
        return cell
    values = {u: dot(row, u) for u in rays}
    if min(values.values()) >= 0:
        return cell
    Hnew = H + (primitive(row),)
    candidates = {u for u in rays if values[u] >= 0}
    for u in rays:
        if values[u] <= 0:
            continue
        for v in rays:
            if values[v] < 0:
                crossing = add(scale(-values[v], u), v, values[u])
                candidates.add(primitive(crossing))
    extreme = []
    for u in candidates:
        tight = tuple(
            tuple(h[j] for j in J) for h in Hnew if dot(h, u) == 0
        )
        if exact_rank(tight) == len(J) - 1:
            extreme.append(u)
    return (Hnew, tuple(sorted(extreme))) if extreme else None


def strict_feasible(cell, marks):
    if cell is None:
        return False
    for h in marks:
        values = [dot(h, u) for u in cell[1]]
        assert min(values) >= 0
        if max(values) == 0:
            return False
    return True


def compare(cells, names, A, J, marks):
    states = [(cell, A) for cell in cells]
    B = B0
    for name in names:
        word, p = LOOPS[name]
        for k in word:
            next_states = {}
            for cell, G in states:
                pivot = G[k]
                for sign in (1, -1):
                    part = clip(cell, scale(sign, pivot), J)
                    if not strict_feasible(part, marks):
                        continue
                    Gnew = tuple(
                        scale(-1, pivot) if i == k else
                        add(G[i], pivot, max(0, -sign * B[k][i]))
                        for i in range(N)
                    )
                    key = (
                        part[1], tuple(evaluate(Gnew, u) for u in part[1])
                    )
                    next_states[key] = (part, Gnew)
            states = list(next_states.values())
            B = mutate(B, k)
        B = tuple(tuple(B[i][j] for j in p) for i in p)
        assert B == B0, name
        states = [(cell, tuple(G[i] for i in p)) for cell, G in states]
    output = {}
    for cell, G in states:
        part = clip(cell, add(G[4], A[4], -1), J)
        if strict_feasible(part, marks):
            output[part[1]] = part
    return list(output.values())


D0 = (0, 0, 0, 0, 2, -1)
K1 = (-1, 0, 1, 0, 0, 0)
K2 = (0, -1, 0, 1, 0, 0)


def neg(j):
    return scale(-1, I[j])


# Each entry is (parameter coordinates, initial map, strict rows, final rays).
SECTORS = {
    "NN": (
        tuple(range(N)), I[:5] + (neg(5),),
        (I[4], I[5]), (D0,),
    ),
    "LN-": (
        (0, 1, 3, 4, 5), (neg(0), I[1], I[0], I[3], I[4], neg(5)),
        (I[4], I[0]), (D0, K1),
    ),
    "LN+": (
        (0, 1, 3, 4, 5), (neg(0), I[1], I[0], I[3], I[4], I[5]),
        (I[4], I[0]), (),
    ),
    "LL-": (
        (0, 1, 4, 5), (neg(0), neg(1), I[0], I[1], I[4], neg(5)),
        (I[4], I[0], I[1]), (D0, K1, K2),
    ),
    "LL+": (
        (0, 1, 4, 5), (neg(0), neg(1), I[0], I[1], I[4], I[5]),
        (I[4], I[0], I[1]), (),
    ),
}


def main():
    for name, (word, p) in LOOPS.items():
        B = B0
        for k in word:
            B = mutate(B, k)
        assert tuple(tuple(B[i][j] for j in p) for i in p) == B0, name
    for name, (J, A, marks, expected) in SECTORS.items():
        cells = [(I, tuple(I[j] for j in J))]
        counts = []
        for word in WORDS:
            cells = compare(cells, word, A, J, marks)
            counts.append(len(cells))
        actual = {evaluate(A, u) for cell in cells for u in cell[1]}
        assert actual == set(expected), (name, actual, expected)
        print(name, tuple(counts), tuple(sorted(actual)))
    print("All five exact comparisons verified.")


if __name__ == "__main__":
    main()
\end{verbatim}
\endgroup

\phantomsection

\end{document}